\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=6.25in,height=9in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{fancyhdr}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Homological dimension and horospherical lattices in simple Lie groups},
  pdfauthor={Qian Peng and Peiwei Wu},pdfdisplaydoctitle=true,bookmarksnumbered=true}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{mainex}[mainthm]{Example}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\hd}{\operatorname{hd}_{\mathbb Z}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\secref}[1]{\S\ref{sec:#1}}
\title{Homological dimension and horospherical lattices\\in simple Lie groups}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle
\begin{abstract}
Every torsion-free discrete Zariski-dense subgroup of infinite covolume
in a connected noncompact simple real Lie group with finite center has
integral homological dimension at most \(d-r\), where \(d\) and \(r\)
are the dimension and rank of the symmetric space. The bound also holds
for infinite-index subgroups of torsion-free uniform lattices. This
proves both dimension conjectures of Connell, McReynolds and Wang in
this setting, with arbitrary module coefficients and without finite
generation.

In rank at least two let \(\Gamma\) be torsion-free, discrete and of
infinite covolume, without assuming density. Nonzero homology above
\(d-r\) forces \(\Gamma\) to contain a horospherical lattice. We
localize such classes in arbitrarily thin regions outside prescribed
compact sets and use a normalizer estimate to find a parabolic
radical rational in the lattice span. Whenever \(\Gamma\) contains
a horospherical lattice, the full unipotent radicals of proper real
parabolics that \(\Gamma\) normalizes and meets in a uniform lattice
have a largest member. We compute \(\hd\Gamma\) from the corresponding
Levi projection.

In every real form, torsion-free discrete subgroups of infinite
covolume meeting a maximal unipotent subgroup in a lattice have
maximum homological dimension \(d-o\). Here \(o\) counts white-node
orbits under color-preserving automorphisms of the absolute Dynkin
diagram, ignoring Satake arrows.
\end{abstract}

\section{Introduction}\label{sec:introduction}

For a torsion-free discrete subgroup of the isometry group of a
\(d\)-dimensional symmetric space of noncompact type, noncompactness
of the quotient rules out homology in degree \(d\) with all local
coefficients. How many more degrees does infinite volume exclude?
In a simple group of real rank \(r\), the Iwasawa decomposition
suggests a possible threshold
\[
             n=d-r=\dim N_{\max},
\]
where \(N_{\max}\) is a maximal unipotent subgroup. A uniform lattice in
\(N_{\max}\) has homological dimension \(n\), as its compact nilmanifold
shows.

Infinite volume alone does not give this bound. In \(\mathrm{SL}_4(\R)\)
the upper unitriangular group has dimension six, yet an infinite-index
subgroup of a torsion-free nonuniform lattice can have homological
dimension \(8=d-1>6=d-r\). The subgroup preserves a two-plane. The
upper right block contributes four dimensions and the two diagonal
factors contribute two each. We shall see why this excess forces a
horospherical lattice and why Zariski density rules it out.

Throughout, \(G\) is a connected noncompact simple real Lie group with
finite center, \(K\) is maximal compact, and \(X=G/K\).
Zariski density refers to the adjoint image in the real algebraic adjoint
group. For a discrete group \(\Gamma\) we use the convention
\begin{equation}\label{eq:hd}
 \hd(\Gamma)=\inf\{j\ge0: H_i(\Gamma;M)=0 \text{ for every } i>j
                \text{ and every left } \Z[\Gamma]\text{-module }M\}.
\end{equation}

\begin{mainthm}\label{thm:A}
Let \(\Gamma<G\) be torsion-free, discrete, Zariski dense and of infinite
covolume. Then \(\hd(\Gamma)\le d-r\).
\end{mainthm}

This proves Conjecture~1 of Connell, McReynolds and Wang \cite{CMW}
for groups with finite center, without the finite generation
hypothesis. No positive lower bound on the injectivity radius is
required.

To see where density enters, observe that the subgroup in the
example contains a lattice in the entire upper right block.
We call a uniform lattice
in the full unipotent radical of a proper real parabolic subgroup a
\emph{horospherical lattice}, using the connected lift of the radical
in a finite central cover. A discrete subgroup confined to a proper
subspace of a vector radical would not suffice.

\begin{mainthm}[Horospherical obstruction]\label{thm:B}
Suppose \(r\ge2\) and \(\Gamma<G\) is torsion-free, discrete and of
infinite covolume. If \(H_i(\Gamma;M)\ne0\) for some \(i>d-r\) and some
left \(\Z[\Gamma]\)-module \(M\), then \(\Gamma\) contains a horospherical
lattice.
\end{mainthm}

In rank at least two the arithmeticity theorem of Benoist and Miquel
\cite{BM} gives finite covolume for a discrete Zariski-dense group
containing a lattice in the \emph{whole} radical. This is the only use
of density in the proof of Theorem~\ref{thm:A}. In rank one the bound
follows from noncompactness. None of our results requires finite
generation of \(\Gamma\).

How does a class as in Theorem~\ref{thm:B} detect a lattice?
Let \(Y=\Gamma\backslash X\) and \(Y_{<e}=\{y\in Y:\operatorname{inj}_Y(y)<e\}\),
and identify \(M\) with the associated local system on \(Y\).
We first represent the class in the thin part outside an arbitrary
compact set. The block example shows why this alone cannot give
vanishing.

\begin{mainthm}[Localization]\label{thm:C}
Under the group and volume hypotheses of Theorem~\ref{thm:B}, for every
compact \(D\subset Y\), every \(e>0\), every \(i>n\) and every \(M\), inclusion
induces a surjection
\[
                H_i(Y_{<e}\setminus D;M)\longrightarrow H_i(Y;M).
\]
\end{mainthm}

For covers of compact quotients the thin part is empty for small enough
thresholds. This gives Conjecture~2 of Connell, McReynolds and Wang,
again without finite generation.

\begin{maincor}\label{thm:D}
If \(\Lambda<G\) is a torsion-free uniform lattice, then every infinite-index
subgroup \(\Gamma\le\Lambda\) satisfies \(\hd(\Gamma)\le d-r\).
\end{maincor}
\begin{proof}
The cover has infinite volume and inherits the positive lower bound
for the injectivity radius of the compact base. In rank at least two,
taking \(e\) smaller than this bound in Theorem~\ref{thm:C} gives the
assertion. In rank one it follows from top-dimensional duality.
\end{proof}

When the base has cusps the argument breaks down, as the block
example shows.

\begin{mainex}\label{thm:E}
There is a torsion-free nonuniform lattice in \(\mathrm{SL}_4(\R)\)
with an infinite-index subgroup \(\Pi_0\) satisfying
\[
                   \hd(\Pi_0)=8=d-1>6=d-r .
\]
\end{mainex}

The construction in \secref{counterexample} attains the noncompact
upper bound. Whether a torsion-free discrete Zariski-dense subgroup
of infinite covolume can attain \(d-r\) in higher rank remains open
in general.

Does the entire group preserve a parabolic when the bound fails?
Theorem~\ref{thm:B} finds a lattice using a single stabilizer.
The lattice need not be normal. The next result produces a
canonical normal one, even when the original lattice was given
without a homological hypothesis.

\begin{mainthm}[The largest normalized radical]\label{thm:F}
Suppose \(r\ge2\) and \(\Gamma<G\) is torsion-free, discrete and of
infinite covolume. If \(\Gamma\) contains a horospherical lattice
(in particular if \(\hd\Gamma>d-r\)), there is a largest unipotent
radical \(V\) of a proper real parabolic such that
\[
 \Gamma\le P=N_G(V),\qquad \Gamma\cap V\text{ is a uniform lattice in }V .
\]
Write \(f:G\to G_{\rm ad}\) for the adjoint covering. The image
\(\overline\Gamma\) of \(f(\Gamma)\) in the Levi quotient
\(f(P)/f(V)\) is discrete and
\begin{equation}\label{eq:levi-formula}
 \hd\Gamma=\dim V+\sup_{E\le\overline\Gamma}\hd E ,
\end{equation}
where \(E\) ranges over finitely generated torsion-free subgroups,
including the trivial group.
\end{mainthm}

We order the radicals by inclusion, requiring both normalization by
\(\Gamma\) and a lattice intersection. The projection may have torsion,
which accounts for the supremum in~\eqref{eq:levi-formula}. In
Example~\ref{thm:E} the block radical contributes four dimensions.
After passage to finite index the two factors in the derived Levi
give compact hyperbolic surfaces, each contributing two more.

The normalization condition is essential. In the \((2,1)\)-block
parabolic of \(\mathrm{SL}_3(\R)\), take
\(\Z^2\rtimes\Lambda(3)\), where \(\Lambda(3)\) is the principal
congruence subgroup of level three in \(\mathrm{SL}_2(\Z)\).
This group is torsion-free by the congruence argument in
\secref{counterexample} and has infinite covolume by Borel density
\cite{BD}. It meets two distinct maximal unipotent groups in lattices,
obtained by adjoining to the translation plane the upper or the lower
unipotents of the two-by-two block. Neither group is normalized by
\(\Lambda(3)\), and no unipotent group contains both. The translation
plane itself is the largest normalized radical. Any larger unipotent
radical containing it would determine an invariant line in the plane,
whereas the two elementary unipotents in \(\Lambda(3)\) have no
common invariant line.

In fact \(V\) in Theorem~\ref{thm:F} is invariant under the
commensurator of \(\Gamma\). For a normal subgroup of finite
index its largest radical is normalized by \(\Gamma\) by uniqueness,
and the lattice condition is unchanged by finite index. Thus the
two largest radicals agree. Passing to the normal core proves the
same for any finite-index subgroup, and conjugation gives the claim.
In particular a torsion-free discrete group of infinite covolume
satisfies \(\hd\Gamma\le d-r\) whenever its commensurator is contained
in no proper real parabolic. In rank one this follows directly from
noncompactness.

How large can the dimension be if \(\Gamma\) contains a lattice
in a maximal unipotent subgroup? In \(\mathrm{SL}_m(\R)\), \(m\ge2\),
the relevant symmetry is the reversal of the \(m-1\) nodes of the
Dynkin diagram. Each orbit imposes one determinant condition when
the group normalizes the maximal unipotent subgroup. The same orbit
count gives the maximum even without normalization by \(\Gamma\).

In general we mark the nodes of the absolute Dynkin diagram defining
a minimal real parabolic after complexification. These are the white
nodes of the Satake diagram. Let \(o\) count their orbits under all
automorphisms of the absolute diagram preserving the marked set and
the Cartan matrix, disregarding the Satake arrows.

\begin{mainthm}\label{thm:G}
Fix a maximal unipotent subgroup \(N<G\). Among torsion-free
discrete subgroups \(\Gamma<G\) of infinite covolume for which
\(\Gamma\cap N\) is a uniform lattice in \(N\), the maximum of
\(\hd\Gamma\) is \(d-o\). It is attained by groups normalizing \(N\).
\end{mainthm}

For the split group above, \(o=\lfloor m/2\rfloor\). If \(o=r\), the
lattice in \(N\) alone attains the maximum. Section~\ref{sec:split}
gives an equality criterion when \(\Gamma\) normalizes \(N\).
In rank at least two, mark also the nodes defining the largest
normalized radical in Theorem~\ref{thm:F}. Counting orbits
preserving both markings gives the exact maximum for each
prescribed radical when \(G\) is linear
(Proposition~\ref{prop:prescribed}). Thus in \(\mathrm{SL}_3(\R)\)
a group as in Theorem~\ref{thm:G} attaining four must normalize
\(N\). In \(\mathrm{SL}_4(\R)\) the maximum seven is attained
also with largest normalized radical of block type \((1,2,1)\).
On finite covers some prescribed radicals cannot occur at all,
as we show using Deligne's theorem in Example~\ref{ex:cover}.

\subsection{Relation to earlier work}

For simple groups with property~\(\mathrm{T}\), Connell, McReynolds
and Wang ask in Question~1 whether reaching the threshold already
forces a finitely generated torsion-free discrete Zariski-dense
subgroup to be a lattice. They also ask this in the absence of
parabolic elements.
For torsion-free arithmetic lattices the Borel--Serre formula \cite{BS} uses rational
rank. When it equals \(r\), restriction to subgroups already gives
the bound \(d-r\). In Example~\ref{thm:E} the rational rank is one.
In Theorem~\ref{thm:G} there is no given arithmetic structure on
\(G\). The rational structure on the nilpotent group alone imposes
one determinant equation per orbit.

The natural flow of Connell, McReynolds and Wang gives surjectivity
from the thin part starting at a critical index
\cite[Theorem~1.6]{Flow}, \cite[Theorem~1.1]{CMW}. Their estimates
for finitely generated dense groups use a regular extremizing
direction in \cite[Theorem~1.4]{CMW} or a regular limit cone outside
restricted type \(A_2\) in \cite[Theorem~1.5]{CMW}. Their dimension
bounds in Corollaries~1.6 and~1.7 also assume a positive lower bound
on injectivity radius. Remark~3 there asks how much homology can
persist in thin regions at infinity.
Theorem~\ref{thm:C} gives a threshold depending only on the symmetric
space and allows us to avoid any prescribed compact set. If a class
survives above that threshold, Theorem~\ref{thm:F} describes the group.

For infinite-index subgroups of torsion-free uniform lattices, Xuyang
Peng \cite[Theorem~3.4]{XP} obtains the bound \(d-2\) in higher rank
and, when \(r\ge3\), vanishing in degree \(d-2\) for submodules of
permutation modules. Fr\k{a}czyk and Lowe
\cite[p.~4]{FL} announce further work on homological vanishing in
infinite volume.

We treated rank two in \cite[Theorem~2 and Corollary~3]{WP2}.
Our earlier preprint on ends \cite[Theorems B, C and E]{WP} gives the
bound \(d-2\) for Zariski-dense groups of infinite covolume and integral
localization in codimension two for \(r\ge3\). In the absence of
nontrivial adjoint unipotents it also gives zero image from sufficiently
thin parts in degrees above \(d-r\) with arbitrary local coefficients.

The gap in these estimates for dense groups is already visible in rank
three. The bound \(d-2\) leaves the vanishing of \(H_{d-2}(\Gamma;M)\)
to prove for arbitrary \(M\). One can go further if the Cartan projection
escapes a family of walls. In every rank \(r\ge2\) we proved in
\cite[Theorem~F]{WP} that
\[
 \hd(\Gamma)\le d-\max\{r,D_\beta\},\qquad
 D_\beta=r-1+\sum_{\alpha>0,\,\alpha\perp\beta}\dim\mathfrak g_\alpha,
\]
provided that, for some restricted root \(\beta\), the distance from
the Cartan projection of \(\gamma\) to the union of the Weyl translates
of \(\ker\beta\) tends to infinity as \(\gamma\) leaves finite subsets
of \(\Gamma\). This bound needs no density hypothesis and is stronger
than \(d-r\) when \(D_\beta>r\).

Here Theorem~\ref{thm:C} localizes every class above \(d-r\) without
this escape condition. Theorem~\ref{thm:B} extracts a horospherical
lattice from a nonzero class in this range even when semisimple and
unipotent elements occur together in the thin part. For the semisimple
projection we adapt the block contraction in the proof of
\cite[Lemma~3]{WP}. The centralizer estimate and flag argument of
\cite[Lemmas~5 and~6]{WP} will apply to flags that may also contain
unipotent groups. We give both arguments in full, so the proofs here
are independent of those preprints.

In \cite[\S9.1]{WP} we constructed a subgroup of \(\mathrm{SO}_0(3,3)\)
of homological dimension eight. Example~\ref{thm:E} realizes the same
cusp model in \(\mathrm{SL}_4(\R)\) up to central isogeny and
commensurability. Koch and Schwermer give the arithmetic boundary
fibration \cite[Theorem~4.2 and Proposition~4.3]{KS} and discuss
indefinite quaternion algebras in \cite[Remark~7.3]{KS}.
For a division algebra over \(\Q\) split at infinity, the two
norm-one factors in the derived Levi each contribute a hyperbolic
plane. Thus for neat level the boundary component is a four-torus
bundle over a compact quotient of \(\mathbb H^2\times\mathbb H^2\).
We compute the two factors directly in \secref{counterexample}.

\subsection{Outline of the proof}

Under the group and volume hypotheses of Theorem~\ref{thm:B},
how far out in the thin part can we represent a class of degree \(i>d-r\)?
Poincar\'e duality leads us to compactly supported cocycles of
degree at most the rank minus one. One might push each simplex to
infinity and integrate the cocycle along the homotopy. Each simplex
eventually leaves the support, but infinitely many distant simplices
might pass through it on the way. The primitive need not have
compact support.

The decay of spherical averages in \secref{escape} gives maximal flats
that project properly. Far out in a fixed thick part, we can also
arrange that their projections avoid a prescribed compact set.
Choosing chambers compatibly on faces gives a homotopy on the
\((r-1)\)-skeleton with both properties needed for the primitive.
This proves Theorem~\ref{thm:C}.

A thin point may have several short elements, and these may have both
semisimple and unipotent parts. As the point varies, the corresponding
subgroups give rise to flags. Counting the length of a flag in addition
to the dimension of its stabilizer would cost too many degrees. In
\secref{incidence} we collect the flags of latticed unipotent groups
with a given smallest member. Their upper link either contracts or
reduces the problem to a smaller semisimple group. A centralizer
estimate then eliminates the flags with toral vertices in the range
under consideration. If a class survives, at least one lattice
normalizer must contribute in that degree.

What does this tell us about the lattice? The estimate we need is
\[
            i-(d-r)\le b-\delta .
\]
Here \(b\) is the dimension of a split torus in the algebraic closure
of the normalizer, and \(\delta\) counts the missing unipotent
directions. Since the left side is positive, some nonzero split
direction annihilates all the missing weights. In \secref{span}
a preliminary count puts a full parabolic radical in the
lattice span \(U\). A torus in the kernel of the semisimple
projection then acts on the span with finite kernel, allowing us
to use \(\dim U\) in the sharper estimate above.

In Example~\ref{ex:irrational} the span contains a three-dimensional
first-row radical, but the lattice meets it in rank only two.
We use the strict inequality to control field conjugates in the
complexification of the rational Lie algebra of the lattice. If all
the conjugates of one nonzero radical are parabolic radicals, their
sum is again a parabolic radical, now rational in the span. For many
markings, derivations recover the ambient grading. For an interior mark of
type \(A\), two matrix algebras act on the bracket of the radical
with a conjugate. If the conjugate fails to be parabolic, these
actions impose a dimension loss. In the remaining cases we use a
simple Levi factor or a split central direction.

With descent in hand, we show in \secref{conclusion} that full
latticed radicals alone compute the high-degree equivariant homology
of the unipotent poset. This gives Theorem~\ref{thm:B} and hence
Theorem~\ref{thm:A}. For Theorem~\ref{thm:F} we intersect a latticed
radical with the unipotent radical of the algebraic closure of the
group. The intersection may be too small, but the span of its
translates recovers a full radical.

For Theorem~\ref{thm:G} the question becomes how many independent
determinant conditions the lattice imposes. In \secref{split} we
recover the marked diagram of a minimal parabolic from degree-zero
derivations in ranks at least three and treat the low ranks directly.
When the group does not normalize the given maximal unipotent
subgroup, the determinant conditions give a lower bound on the
rational rank of the algebraic envelope of the projected action.
The appendix gives an equivalent finite lifting formulation of the
coefficient condition in~\eqref{eq:hd}.

\section{Coefficients and lattice spans}\label{sec:conventions}

We first pass to the adjoint group. This lets us use algebraic
normalizers while keeping the coefficient module unchanged.
The projection to the adjoint group has finite kernel and is proper.
It embeds \(\Gamma\) discretely, preserves the symmetric space and
preserves finiteness of covolume. We work in the adjoint group until
\secref{conclusion}. The action preserves orientation by connectedness.
The stabilizers in \(\Gamma\) are finite and hence trivial. As \(X\)
is contractible, ordinary homology on \(Y\) with the local system \(M\)
computes \(H_*(\Gamma;M)\). For example one can use cellular chains of
\(X\) as a free right resolution with \(xg=g^{-1}x\) and tensor over the
group ring with the left module \(M\). We use group homology and the
extension spectral sequence as in \cite[Chapters III and VII]{Br}.
By Poincar\'e duality with local coefficients \cite{Bredon},
\[
        H_i(Y;M)\simeq H_c^{d-i}(Y;M).
\]
In particular \(H_d(Y;M)=0\) for noncompact \(Y\), since a nonzero
parallel section has support the entire connected manifold.

For a real algebraic group \(L\) let \(s(L)\) denote its dimension modulo a maximal compact.
Its identity component modulo a maximal compact is contractible by the usual Lie group
decomposition. A free proper action of a discrete group on a contractible \(m\)-manifold
gives homological dimension at most \(m\). All subgroups of \(\Gamma\) therefore have a
finite upper bound \(d\).

We will often pass from a subgroup \(E\le\Gamma\) to a finite-index
subgroup \(E_0\le E\). A bound on homological dimension for the latter
passes to \(E\). Indeed, every module embeds in the coinduction of its
restriction by sending \(m\) to the function \(x\mapsto xm\) on \(E\)
with values in the restricted module. This map is injective even when
the index is not invertible on the module. Since coinduction agrees with
induction at finite index, Shapiro's lemma gives vanishing for the
coinduced module above the bound for the subgroup. The long exact
sequence thus expresses each homology group in this range as a quotient
of the group one degree higher with coefficients in the cokernel.
Repeating the argument eventually takes us past the finite upper
bound. The same reasoning applies to the relative chains in
\secref{incidence}.

In a real unipotent matrix group a discrete subgroup is a uniform lattice in its real
algebraic closure \cite{Ra}. This connected group is called its lattice span. Its Lie
algebra is the real span of the logarithms. Their rational span defines the Malcev rational
structure. A connected subgroup is latticed by intersection precisely when its Lie algebra
is rational for that structure. A normalizer of the discrete group acts rationally on the
span and preserves the absolute value of the volume determinant. The same holds on lower
central terms, which are rational. Exponential and logarithm are polynomial inverses here.

We use the same letter for an algebraic group and its group of real
points when the field is clear. We distinguish algebraic connectedness
from the ordinary identity component \(H(\R)^0\) when passing to
discrete subgroups. Lower-case Fraktur letters denote Lie algebras.
In a real parabolic the word \emph{radical} below always means
\emph{unipotent radical}. Its Lie algebra is the sum of the positive
degrees of a parabolic grading. We use standard facts on real reductive
groups and their root systems as in \cite{Bo,Bou,He}.

\section{Escape of maximal flats}\label{sec:escape}

For the proof of Theorem~\ref{thm:C}, assume \(r\ge2\) and
\(\operatorname{vol}(Y)=\infty\). A maximal flat in \(X\) determines an
apartment, its unit sphere at infinity. Write \(p:X\to Y\) for the
covering map and \(o=K\). Call a flat or a sector \emph{proper} if
the restriction of \(p\) to it is proper. We need to find flats
specified by pairs of chambers. The first step is to estimate a return
probability for a single chamber.

\subsection{Boundary facts used in the construction}\label{sec:boundary}

We use the Cartan and Iwasawa decompositions and the Tits boundary of a symmetric space
\cite{He,E,BH}. The chamber space \(\mathcal B=G/P\) for a minimal parabolic is a compact
smooth flag manifold. A closed chamber in the Tits boundary is a spherical simplex of
dimension \(r-1\). Write \(\nu_x\) for the invariant probability of the stabilizer of \(x\in
X\) on \(\mathcal B\). These are positive smooth measures, equivariant in \(x\). For each
\(b<\infty\) there is a uniform constant \(C_b\) with
\begin{equation}\label{eq:comparison}
\nu_z\le C_b\nu_x\qquad(d(x,z)\le b).
\end{equation}
Indeed, by equivariance we may move \(x\) to the origin. The points
\(z\) then have representatives in a compact subset of \(G\), so the
Jacobians of their actions on the compact flag manifold are uniformly
bounded.

For \(H\) in the closed positive chamber of a fixed maximal split Lie algebra \(\mathfrak
a\), write \(x_H(C)\) for the point at parameter \(H\) in the sector from \(x\) to the
chamber \(C\). Thus at the origin it is \(k\exp H\,K\) when \(C=kP\). The sector is
Euclidean. For the same \(C,H\),
\begin{equation}\label{eq:rays}
d(x_H(C),z_H(C))\le d(x,z).
\end{equation}
Indeed the equal-speed rays to the same ideal point are asymptotic, and their distance is
convex and bounded above, hence nonincreasing. This applies also to any ideal point on a
chamber wall.

Opposite ordered chambers form the open full-measure orbit in \(\mathcal B^2\) by the Bruhat
decomposition. An opposite pair determines a unique maximal flat, written \(F(C,C')\). This
follows also from the stabilizer \(MA\) of the ordered pair, with \(A=\exp\mathfrak a\) and
\(M=Z_K(A)\), preserving the standard flat. The pair parametrizes the flat with its chosen
chamber, and its other chambers are labelled equivariantly by the finite Weyl group. Each
such label, for independent \(C,C'\) of law \(\nu_x\), has marginal law \(\nu_x\), by
invariance and transitivity. The distance from \(x\) to \(F(C,C')\) is finite almost surely
and has a distribution independent of \(x\).

We use the spherical metric in each apartment. A pair of points at Tits distance less than
\(\pi\) has a unique shortest arc, given by the great-circle arc in any common apartment.
This is the CAT(1) property. On a finite union of closed chambers the endpoint-to-ray map,
evaluated at finite time with basepoint varying in \(X\), is continuous. On one apartment
this follows from convergence of rays in a flat and~\eqref{eq:rays}, or from the cone
topology on the boundary of a proper CAT(0) space. Finitely many such descriptions agree on
intersections. We use the Tits metric for constructing arcs and only the cone topology for
evaluating rays.

\subsection{Spherical averages}\label{sec:averages}

A return estimate for an entire flat must also control points close
to the walls of its Weyl chambers. We therefore need decay that is
uniform in the direction of travel.

\begin{lemma}\label{lem:decay}
Let \(L\subset Y\) be compact and \(a>0\). For \(H\in\overline{\mathfrak a^+}\) and
\(\operatorname{inj}(p x)\ge a\) we have
\begin{equation}\label{eq:decay}
\nu_x\{C:p(x_H(C))\in L\}\le C_{a,L}\exp(-\eta\|H\|)
\end{equation}
for some \(\eta>0\) depending only on \(G\) and the metric.
\end{lemma}
\begin{proof}
We first estimate the norm of the spherical average and then
recover the pointwise bound by integrating over a small embedded
ball. Let \(T_H f(px)=\int f(p(x_H(C)))\,d\nu_x(C)\).
In \(L^2(\Gamma\backslash G)\) it is the compression of right
translation by \(\exp H\) to \(K\)-fixed vectors, with probability
Haar measure on the fiber. There is no nonzero invariant vector
since the quotient has infinite volume. We apply Oh's matrix
coefficient estimate
\cite[Theorem~1.1]{Oh} over \(\R\) throughout. For a complex simple
group we take the restriction of scalars from \(\mathbb C\) to \(\R\).
The resulting bound is
\[
                        \|T_H\|_{2\to2}\le C e^{-\eta\|H\|}.
\]
For a simple adjoint real group of rank at least two the subgroup generated by unipotent
one-parameter groups is the connected group. Thus the no-invariant-vector hypothesis of that
estimate is satisfied.

To use the estimate on all real points of the algebraic adjoint
group, we may induce the representation from its identity component
of finite index. The restriction back to that component is a finite
sum of twists, still without invariant vectors. In the induced
representation the translates under the full maximal compact of
a vector fixed by the maximal compact of the identity component
span a space of dimension at most the component index.

For uniformity up to the walls it suffices to use one root, the
highest root \(\alpha\) of the reduced system of nonmultipliable
restricted roots. In type \(BC_r\) this is \(2e_1\). The singleton
is a strongly orthogonal system in the sense of
\cite[Theorem~1.1]{Oh}. The simple roots of this reduced system
define the same chamber, and all their coefficients in \(\alpha\)
are positive. Thus \(\alpha(H)\ge c'\|H\|\) on the closed chamber.
The single rank-one spherical function is bounded by
\(C(1+\alpha(H))e^{-c\alpha(H)}\), giving exponential decay even
on the walls.

Now fix \(0<b<\min(1,a/2)\). A return to the given compact set
implies a return to its enlargement from every nearby starting
point. More precisely, for every \(z\in B(x,b)\),
\eqref{eq:comparison}--\eqref{eq:rays} give
\[
   \nu_x\{C:p(x_H(C))\in L\}\le C_b T_H{\bf1}_{N_b(L)}(pz),
\]
where \(N_b\) denotes the closed metric neighborhood. The ball projects
injectively with model volume \(v_b\). Integration over this ball and
Cauchy--Schwarz give~\eqref{eq:decay} with constant
\(C_b C v_b^{-1/2}\operatorname{vol}(N_b(L))^{1/2}\). Closed bounded
neighborhoods of compact sets here are compact.
\end{proof}

\begin{proposition}\label{prop:flats}
For \(\nu_x^2\)-almost every pair \(C,C'\) the flat \(F(C,C')\)
is defined and proper. For any compact \(L\subset Y\) and \(a>0\),
the probability that its projection meets \(L\) tends to zero as
\(px\) leaves compact subsets of the \(a\)-thick part of \(Y\).
\end{proposition}
\begin{proof}
The flat determined by two independent chambers need not pass through
the basepoint. We first prove both assertions for a flat through \(x\),
rotated uniformly by its compact isotropy group. In each of the finitely
many Weyl sectors a Euclidean 1-net of polynomial counting growth
suffices. Each rotated net point has the law of \(x_H(C)\) for the
corresponding parameter, whichever sector it belongs to. If the flat
meets \(L\) in projection, some net point projects into \(N_1(L)\).
Summing~\eqref{eq:decay} gives a tail tending to zero beyond radius
\(R\), uniformly for \(\operatorname{inj}(px)\ge a\). Within bounded
radius a return is impossible once \(px\) leaves a sufficiently
large compact set. We obtain two conclusions.

\begin{enumerate}
\item For each \(x\), almost every flat through it is proper. Indeed,
for \(a<\operatorname{inj}(px)\) the tail is summable for each
member of a countable compact exhaustion, and the projection is
continuous on closed bounded balls in the flat.
\item For each fixed compact \(L\), the probability of hitting \(L\) tends to zero uniformly
as \(px\) escapes compact sets with injectivity radius at least \(a\).
\end{enumerate}

We now pass to \(F(C,C')\) for two independent chambers. For properness
only the measure class matters. Integrating the first
assertion over basepoints of \(X\) shows that Haar-almost every \(g\in G\) has \(gA K\)
proper, by disintegration over \(G/K\). Properness is measurable by compact exhaustion and
countable nets. The property is constant on fibers of \(G\to G/MA\), so it holds in the
smooth measure class of the opposite orbit. This is the class of the independent pair
distribution by positivity of its density.

For avoidance we also need quantitative control of the change of
basepoint. In a frame taking \(x\) to the origin, opposite pairs
are represented by \(gMA\). Given \(\delta>0\), exhaustion gives
a compact set \(Q\subset G\) of representatives whose image has
probability \(>1-\delta\). If a flat from \(Q\) hits \(L\), the
point of the hit belongs to a sector from \(go\) based at a Weyl-labelled chamber of this
pair in origin coordinates. By~\eqref{eq:rays} the corresponding sector from \(o\) hits
\(N_B(L)\) after returning to the original frame, where \(B=\max_{g\in Q}d(o,go)\). Each of
the finitely many chamber marginals has law \(\nu_x\) \emph{before} restricting to \(Q\).
The union bound and the preceding sector estimate bound the limsup by \(\delta\). Letting
\(\delta\) decrease proves
\begin{equation}\label{eq:escape}
\Pr_{\nu_x^2}\{p(F(C,C'))\cap L\ne\varnothing\}\longrightarrow 0
        \quad(px\to\infty,\ \operatorname{inj}(px)\ge a).
\end{equation}
No lower bound on injectivity radius along the apartment has been used.
\end{proof}

\section{Localization with arbitrary local coefficients}\label{sec:localization}

Almost every pair of chambers gives a proper flat. How can we
choose directions on adjacent simplices so that the homotopies
agree on common faces? A single vertex can belong to many simplices.
We shall choose chambers in order of increasing dimension, allowing
for changes of basepoint along a chain of faces.

Fix a compact set \(L\) and \(a>0\). The map we construct may depend
on both. Let \(k=r-1\) and give \(Y\) a locally finite triangulation
whose simplices have \emph{lifts} of diameter at most 1. This bound
controls the change of basepoint from a face to a simplex. For this
or any finer prescribed mesh one may triangulate subordinate to a
locally finite cover by evenly covered normal balls whose lifts have
diameter less than the mesh.

We seek a \(\Gamma\)-equivariant map \(\xi\) from the lifted
\(k\)-skeleton to the spherical building. For each lifted simplex
\(\sigma\) let \(x_\sigma\) be a vertex, chosen equivariantly.
The image of a simplex will lie in finitely many chambers bounding
proper sectors. At a vertex the sector will be proper from that vertex,
and in positive dimension the sectors will lie in proper flats.
For every simplex sufficiently far out whose vertices have projected
injectivity radius at least \(a\), we also require that \emph{all}
rays from its points \(x\) towards \(\xi(x)\) miss \(p^{-1}L\).

\subsection{Chamber lists}\label{sec:lists}

At each step one new chamber must work for all the facets at once.
We begin by bounding the number of conditions this imposes. Let
\(W_0\) be the Weyl group and, for an opposite pair \(C,C'\), let
\(\mathcal L(C,C')\) list all \(|W_0|\) closed chambers in its
apartment. At a vertex we list just one chamber. At a \(j\)-simplex,
\(1\le j\le k\), we seek a single chamber \(C'\) opposite each
chamber \(C\) on the lists of the facets. The list for the simplex
is then the concatenation of all the lists \(\mathcal L(C,C')\).
Allowing repetitions, the list sizes are bounded by
\(m_0=1,\ m_j=(j+1)|W_0|m_{j-1}\). Thus at most
\(N=\max_{1\le j\le k}(j+1)m_{j-1}\) input chambers occur at any
step. Their order is immaterial.

For properness alone it suffices to work with sets of full measure.
Let \(\mathcal G_0\) be the \(\Gamma\)-invariant set of chambers whose sectors
are proper from any basepoint. Properness from one fixed point suffices by~\eqref{eq:rays},
and \secref{escape} gives conullity. Recursively retain in \(\mathcal G_h\subset\mathcal
G_{h-1}\) those \(C\) for which almost every \(C'\) is opposite, gives a proper flat and has
\(\mathcal L(C,C')\subset\mathcal G_{h-1}\). These sets are measurable and conull by Fubini,
the proper-pair assertion, and the marginal laws in \secref{escape}. The meaning of null
sets does not depend on the basepoint by~\eqref{eq:comparison}. A \(j\)-simplex will have
its list in \(\mathcal G_{k-j}\). This alone permits the choice at an arbitrary simplex once
the facet lists have been chosen.

Avoidance of a compact set requires a quantitative version of this
argument. We must bound the probability of failure for a new chamber
\emph{given} a chamber already chosen on a face. At each change of
basepoint this conditional probability may increase by a factor
\(C_*=C_1\) from~\eqref{eq:comparison}, enlarged to at least 1.
In dimension \(0\le j\le k\) let \(\epsilon_j>0\) bound the
measure we allow for exceptional input chambers. Starting with
\(\epsilon_0<1/4\), we proceed recursively. For \(0\le j<k\)
we choose first the conditional failure bound \(\lambda_j>0\)
and then \(\epsilon_{j+1}\) so that
\[
         NC_*^{k+1}\lambda_j<1/2,\qquad
         |W_0|\epsilon_{j+1}<\lambda_j\epsilon_j/4 .
\]
With these numbers fixed, let \(B>1\) be large enough that
\(d(x,F(C,C'))>B\) has probability less than
\(\min_{j<k}\lambda_j\epsilon_j/8\) for an independent pair,
uniformly in \(x\). To allow for the distance to the flat and the
successive changes of basepoint we enlarge the compact set to
\(L^+=N_{B+k+3}(L)\). A pair at \(x\) is \emph{acceptable} if it is
opposite and its flat is proper, comes within distance \(B\) of
\(x\) and misses \(L^+\) in projection. Properness and opposition hold
almost surely. Thus by~\eqref{eq:escape} the failure probability
at sufficiently distant \(a\)-thick points is less than
\(\min_{j<k}\lambda_j\epsilon_j/2\).

To keep track of basepoint changes we introduce, for every integer
\(b\ge0\), sets \(S_j(x,b)\subset\mathcal G_{k-j}\) by descending
induction on \(j\). At the last stage \(S_k(x,b)=\mathcal G_0\).
For \(j<k\) we retain those \(C\in\mathcal G_{k-j}\) for which the
\(\nu_x\)-probability over \(C'\) that at least one of the following
tests fails is at most \(C_*^b\lambda_j\).

\begin{enumerate}
\item The pair is acceptable at \(x\) with the distance allowance enlarged to \(B+b\). The
avoided compact set remains \(L^+\).
\item Every output chamber belongs to \(S_{j+1}(x,b)\).
\end{enumerate}

At sufficiently distant \(a\)-thick points we have
\(\nu_x(S_j(x,0)^c)<\epsilon_j\). Indeed, the joint failure
probability is at most \(\lambda_j\epsilon_j/2+|W_0|\epsilon_{j+1}\)
by~\eqref{eq:escape}, the marginal laws and induction. This joint
probability is the mean of the conditional failure probability
over the input chambers. Markov's inequality bounds the measure
of the exceptional inputs by this mean divided by the conditional
threshold. The second inequality in the recursion gives the
claimed strict bound.

The reason for allowing the two bounds to grow with each change
of basepoint is the inclusion
\begin{equation}\label{eq:transport}
d(x,z)\le1\quad\Longrightarrow\quad
                   S_j(x,b)\subset S_j(z,b+1).
\end{equation}
This follows by descending induction. A success for fixed \(C,C'\) at \(x,b\) is a success
at \(z,b+1\) by the triangle inequality and the output inclusion already proved. The new
failure probability increases by a factor of at most \(C_*\) by~\eqref{eq:comparison}. This
proves~\eqref{eq:transport} without requiring independent choices on adjacent cells.

There is a single compact set beyond which the estimates hold and
the probability that a sector from \(x\) hits \(L\) is \(<1/4\)
for \(a\)-thick \(px\). Call a simplex exterior if \emph{all}
its vertices are \(a\)-thick and outside this compact set. Every
face of an exterior simplex is exterior. At such a vertex the two
exceptional sets together have measure less than one, so we can
choose \(C\in S_0(x,0)\) whose sector misses \(L\). At any other
vertex an arbitrary \(C\in\mathcal G_k\) suffices.

At an exterior \((j+1)\)-simplex the facet chambers belong to \(S_j(x_{\rm facet},j)\),
hence to \(S_j(x_{\rm simplex},j+1)\) by~\eqref{eq:transport}. The probability of a failure
for any of these finitely many input chambers with one common new \(C'\) is at most \(N
C_*^{j+1}\lambda_j<1/2\). Thus all output chambers may be chosen in \(S_{j+1}(x_{\rm
simplex},j+1)\) with the required control of the apartments. At
other simplices the conull sets \(\mathcal G\) suffice. All these
conditions are equivariant. Since lifted simplices have trivial
stabilizers, we may make each choice on one lift and transport it
by the deck action.

\subsection{Coning in the building}\label{sec:coning}

The lists tell us where to look for a cone point at each stage.
At a vertex we use an interior point of its chamber. Suppose the
map on the boundary of a \(j\)-simplex, \(1\le j\le k\), is given
and lands in its facet lists. Its image is a finite
union of pieces of spherical dimension at most \(j-1\). More precisely, within the input
chambers it is covered by finitely many intersections with linear subspaces in the round
sphere models of vector-space dimension at most \(j\). This is true at vertices. To extend,
choose a point in the interior of the new chamber \(C'\) which is not antipodal to any
boundary point in any of the finitely many paired apartments. This is possible since
\(j-1<r-1\), and the antipodal images in question are contained in finitely many proper
subspheres. Join the boundary values to that point by the unique arcs of length \(<\pi\),
using the simplex as a cone on its boundary. The paired apartment for each input chamber
contains the arcs. Where descriptions overlap they agree by uniqueness. Compactness of the
finitely many closed pieces and continuity of these arcs away from antipodes give
continuity.

The arcs lie in the span of the previous linear subspace and the new point. Cutting by the
finitely many output chambers, with changes of spherical coordinates by isometries, proves
the induction statement for the next step. This gives the promised \(\xi\).

Let \(h_t(x)\) be the point at distance \(t\) along the ray from \(x\)
to \(\xi(x)\). Continuity of ray evaluation on finite unions of chambers
gives an equivariant homotopy starting with inclusion on the lifted
\(k\)-skeleton. We distinguish two properties of its projection.

\begin{itemize}
\item On each individual simplex, \(p h_t\) leaves every compact set uniformly as
\(t\to\infty\). For each of its finitely many apartments choose a fixed base in the flat.
The rays from that base stay in the flat and their time-\(t\) points leave every compact set
in the quotient uniformly by properness. The rays from points of the simplex are at bounded
distance by~\eqref{eq:rays}, so the same conclusion follows by
enlarging the compact set. At a vertex it follows from properness
of the sector.
\item On every exterior simplex, \(p h_t\) misses \(L\) for \emph{all} \(t\ge0\). For
positive dimension each selected flat comes within \(B+k\) of the chosen vertex and misses
\(L^+\) in projection. The starting points of the simplex are within distance 1 of the
vertex. Comparison with the ray from a nearest point in the flat
by~\eqref{eq:rays} proves the assertion. At a vertex it is precisely
the sector test.
\end{itemize}

The first property makes the sum over time finite on each simplex.
The second will give finite support on the closed subcomplex where
we need a primitive.

\subsection{Compactly supported cochains}\label{sec:supports}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Fix \(U=Y_{<e}\setminus D\) with \(D\) compact. By duality we want to
represent compactly supported cohomology classes in the relevant
degrees inside this open set. We shall construct a primitive of finite
support on a closed subcomplex covering its complement.

A smooth triangulation and local subdivision give a locally finite
triangulation of mesh \(<\min(1,e/4)\) as above. Let \(A_0\) consist
of the closed simplices meeting \(Y\setminus U\), together with their
faces. Outside a compact set
its vertices have injectivity radius at least \(a=e/2\), since injectivity radius is half
the infimum of deck displacements and is 1-Lipschitz. Only finitely many simplices meet any
fixed compact neighborhood of \(D\). It follows that all but finitely many simplices of
\(A_0^{(k)}\) are exterior once the compact set to be avoided has
been specified.

Let \(\alpha\in H_c^j(Y;M)\), \(1\le j\le k\), and represent it by
a singular relative cocycle \(z\) for \((Y,Y\setminus L)\) with
\(L\) compact. We construct the homotopy for this \(L\) and the
thickness just fixed. A fixed vertex order on the base makes the
prisms on the universal cover compatible on faces. On each oriented
\((j-1)\)-simplex of \(\widetilde A_0\) we sum the values of the
equivariant lift of \(z\) over the prisms for successive unit time
intervals, with a minus sign. Escape on the simplex makes this
sum finite. The resulting cochain \(b\) is equivariant and has finite
support modulo \(\Gamma\), since \(z\) vanishes on singular simplices
outside \(L\) and exterior simplices avoid \(L\) throughout the
homotopy. In terms of the prism operator \(P_m\) between \(h_m\)
and \(h_{m+1}\), we have
\[
    b(\tau)=-\sum_{m\ge0} z(P_m\tau),\qquad
    \partial P_m+P_m\partial=(h_{m+1})_\#-(h_m)_\# .
\]
Here and below the same symbol denotes a cochain and its equivariant lift.

For each \(j\)-simplex there is an integer time after which the
simplex and all its faces remain outside the support.
Summing the prism identity up to this time and using \(dz=0\) gives
\[
                          db=z|_{\widetilde A_0}
\]
on ordered simplicial chains, since the terminal simplex evaluates
to zero. Working on the universal cover trivializes the local system
on every prism while retaining the deck relations.

To compare supports, we take the direct limit over finite unions of
open vertex stars with compact closure. Their complements are
subcomplexes. Relative simplicial comparison on
these pairs identifies finite-support simplicial cohomology with singular compactly
supported cohomology, also with local coefficients. In this description finite sums define
compactly supported simplicial cochains because the triangulation is locally finite. Hence
\(\alpha\) restricts to zero on \(A_0\). For \(j=0\) connected noncompactness gives zero
already on \(Y\).

Exactness for compact supports on the closed subcomplex and its open complement now lifts
\(\alpha\) from \(H_c^j(Y\setminus A_0;M)\). For example one may compute the sequence by the
relative cellular complex on growing finite stars, or by extension by zero for an open
subspace. Naturality of Poincar\'e duality for open inclusions gives surjectivity in degree
\(d-j\) from \(Y\setminus A_0\), which lies inside \(U\). The orientation is invariant since
\(G\) is connected. Degrees above \(d\) vanish by dimension.
\end{proof}

\section{Incidence of latticed unipotent groups}\label{sec:incidence}

Theorem~\ref{thm:C} lets us represent a class above the threshold in
the thin part. The groups generated by short elements vary from
point to point, and so do their stabilizers. We begin with the
problem of estimating the contribution of unipotent groups.
Even the conjugation action of a lattice in a single maximal
unipotent group admits long chains. Counting their lengths as
extra homological dimensions would give too weak an estimate.
We shall see how a larger normal subgroup can make an entire
relative term vanish.

For a real algebraic group \(J\), \(s(J)\) is the dimension of its unipotent radical plus
the symmetric dimension of a reductive Levi, including the split center. Components do not
affect this number. If \(J\) is a closed algebraic subgroup of a reductive group \(L\), then
\[
                         s(J)\le s(L).
\]
In fact a maximal compact in \(J\) is contained in one in \(L\). The orbit through the
corresponding point of the symmetric space is closed, by properness of the action, with
dimension \(s(J)\). The same monotonicity holds for \(J\le L\) with \(L\) arbitrary
algebraic, by using \(L/K_L\) for a maximal compact \(K_L\).

Let \(L\) be reductive, \(D\) discrete in \(L\), and \(D_1\triangleleft D\).
We denote by \(\mathcal
U(D_1)\) the poset of nontrivial connected real unipotent algebraic
groups \(U\) such that \(D_1\cap U\) is a uniform lattice in \(U\).
We denote its order complex by \(|\mathcal U|\), working with
real points unless complexification or descent is specified.
The groups in a chain are ordered by strict inclusion. For any poset \(Z\) with a
\(D\)-action and any left module \(M\), write
\[
 H_i^D(Z;M)=H_i(ED\times_D |Z|;M).
\]
The coefficients here and in relative groups are pulled back from
\(BD\). We denote by \(H_i^D(*,Z;M)\) the homology of the cone of
the chain map induced by projection to \(BD\). Equivalently, we
use the mapping cylinder relative to its source, pulling the local
system back along the cylinder retraction. An empty \(Z\) thus
gives \(H_i(D;M)\).

We will need two kinds of information. The ambient dimension suffices
to bound the homology of a link. Later we must recognize which
normalizers can contribute in a given degree. For that purpose we
keep separate bounds for the kernel of the semisimple projection
and for its image.

\begin{lemma}[Relative estimate]\label{lem:rel}
If \(D\) is torsion-free,
\begin{equation}\label{eq:relative}
\begin{aligned}
 H_i^D(\mathcal U(D_1);M)&=0 &&(i>s(L)-1),\\
 H_i^D(*,\mathcal U(D_1);M)&=0 &&(i>s(L)).
 \end{aligned}
\end{equation}
There is also a more precise estimate. For \(U\in\mathcal U(D_1)\) let \(\Delta=N_D(U)\),
let \(H\) be the algebraic identity component of its Zariski closure and \(R_H=R_u(H)\). Set
\(\Delta_0=\Delta\cap H(\mathbb R)^0\). Write \(S\) for the derived group of a Levi subgroup
of \(H\), and let
\[
 \pi:H(\mathbb R)^0\longrightarrow S_{\rm ad}(\mathbb R)^0,\qquad
 D_0=\ker(\pi|_{\Delta_0}).
\]
Here \(\pi\) is the map to the adjoint semisimple quotient. Closures of algebraic groups and
their subgroups are taken in the Zariski topology unless the ordinary topology is specified.
Let \(J\) be the algebraic identity component of the closure of \(D_0\). In the first line
of~\eqref{eq:relative} one may replace \(s(L)-1\) by the supremum of
\begin{equation}\label{eq:vertex-bound}
s(J)+s(S)
\end{equation}
over just those \(U\) for which the lattice span of \(D_1\cap\Delta\cap R_H\) equals \(U\).
An empty supremum means the entire first group is zero.
\end{lemma}

\begin{proof}
We induct on \(s(L)\), the poset being empty in the compact case.
The filtration by the dimension of the smallest group in a chain
reduces the calculation to one upper link at a time. In order to
apply induction to such a link, we first need discreteness in the
smaller semisimple group.

\par\smallskip\noindent\emph{Discreteness of the semisimple projection.}
We claim that the projection of \(\Delta_0\) is discrete. In a faithful
real representation the fixed subspace of \(R_H\) is invariant by
normality. Repeating on successive quotients gives an invariant
filtration, which we split by a Levi. The diagonal blocks come from
the Levi and the unipotent radical acts
trivially on them. The Lie algebra of the ordinary closure of the projected group is
invariant by the Zariski dense projected subgroup, so is an ideal of the semisimple Lie
algebra.

Near the identity in the adjoint image we have local lifts into
\(S\). For two elements projecting into this neighborhood, the
diagonal blocks of their commutator agree with those of the
commutator of the local lifts, since the central factors cancel.
Thus all diagonal blocks are close to the identity. For any finite
list of commutators of the original elements, a single block-scalar
conjugation puts the entire list in a Zassenhaus neighborhood in
the ambient general linear group.
Indeed, with the blocks in upper triangular order, conjugation by
the successive scalars \(t^{a-1},t^{a-2},\ldots,1\) on \(a\) blocks
contracts all strictly upper blocks as \(t\) tends to zero. The
conjugated subgroup remains discrete.

The strong Zassenhaus lemma \cite[Theorem~8.16]{Ra} puts the list
in a connected nilpotent Lie group. Its class is at most the
dimension \(c\) of the ambient general linear group, by the lower
central series of its Lie algebra and passage from the simply
connected cover. The resulting commutator identity persists on
undoing the conjugation and applying \(\pi\). Thus for projected
elements \(x_j,y_j\) near the identity, the commutators
\(u_j=[x_j,y_j]\) satisfy
\[
            [u_1,[u_2,\ldots,[u_c,u_{c+1}]\ldots]]=1 .
\]
It extends by continuity to a neighborhood in the ordinary closure. Substituting
exponentials of small Lie algebra elements and taking the term linear in each variable gives
nilpotence of the derived Lie algebra of that closure. A semisimple ideal with this property
is zero, proving discreteness. This argument needs no arithmetic hypothesis.

To pass to the identity component we need the finite-index
argument of \secref{conventions} for relative terms. Suppose the
chain calculations for a torsion-free group \(E\) involve complexes
of dimension at most \(l\) in the fiber over
\(BE\), and \(E\) has finite homological dimension. A bound for all coefficients after
restricting to a subgroup of finite index holds before restriction. Indeed coinduction from
that subgroup agrees with induction, and Shapiro applies also to the complexes by the
covering-space description. The embedding of a module into the
coinduction of its restriction gives the same dimension shift with
the cokernel as in \secref{conventions}. The skeletal filtration
supplies a uniform finite bound \(s(L)+l+1\) for subgroups of \(D\),
even for a cone, since all simplex stabilizers act freely and properly
on the symmetric space of \(L\). This will apply in particular to
the preimages of virtually torsion-free subgroups of the projected
linear group. The preimages themselves are torsion-free.

\par\smallskip\noindent\emph{Filtration and contraction.}
We now add vertices to the order complex in descending order of
\(\dim U\). The relative contribution of the orbit of \(U\) is
\begin{equation}\label{eq:link}
H_i^\Delta(*,\mathcal U_{>U};M).
\end{equation}
Indeed the new part is a cone on the upper link, with all its translates. No simplex
contains two vertices newly added at the same stage. Excision on cellular chains yields the
direct sum of~\eqref{eq:link} over orbits. Only finitely many dimensions occur.

For \(V>U\), replace \(V\) by \(N_V(U)\). This connected subgroup strictly contains \(U\),
by the normalizer condition in a nilpotent Lie algebra. It is latticed since
\(\operatorname{Lie} U\) is rational for the lattice of \(V\), and its Lie normalizer is
defined by linear equations over the same rational structure. Here we use Malcev's rational
subgroup theorem \cite{Ra}. The order-preserving replacement is \(\Delta\)-equivariant, lies
below the identity and fixes its image. Such pointwise inequalities give homotopies on order
complexes by triangulating a prism. We can thus restrict to \(V\)'s normalizing \(U\). They
lie in \(H\), by density of their lattice and connectedness. Also \(U\le R_H\), since its
lattice lies in \(\Delta\) and \(\Delta\) preserves \(U\).

Let \(W\) be the lattice span of \(D_1\cap\Delta\cap R_H\). It is normal under \(\Delta\)
and contains \(U\). If \(W>U\), each of the remaining \(V\)'s may be replaced by \(VW\).
Indeed \(V\) normalizes \(W\) by density of its lattice, so the product is unipotent (a
unipotent extension of a unipotent group). The lattice subgroups of the two factors generate
a discrete Zariski dense subgroup of the product in \(D_1\), which is a lattice there. The
inequalities \(V\le VW\ge W\) contract the upper link equivariantly. Its contribution is
zero.

\par\smallskip\noindent\emph{Identification of the upper link.}
When \(W=U\) the contraction is no longer available. We show that
the link can instead be computed in the semisimple quotient.
By the finite-index observation we may work over \(\Delta_0\).
Let
\[
   B=\pi\Delta_0,\qquad
   B_1=\pi\big(D_1\cap\Delta_0\cap [H,H]R_H\big).
\]
The algebraic group \([H,H]R_H\) is the inverse image of the semisimple derived group in the
Levi quotient and so contains every unipotent. The group \(B_1\)
is normal in \(B\). The modified
upper link is isomorphic, as a \(\Delta_0\)-poset, to \(\mathcal U(B_1)\) via \(V\mapsto\pi
V\). We verify this assertion.

\begin{itemize}
\item The image of the lattice is discrete in the ambient adjoint group and uniform in \(\pi
V\) by compactness of the quotient. The kernel on \(V\) is \(V\cap R_H\), since a torus has
no nontrivial unipotents. The fiber over the identity coset of the projected lattice is
compact and equals the quotient of this kernel by its lattice intersection. Thus
\(U\subseteq V\cap R_H\subseteq W=U\). In particular the image \(\pi V\) is nontrivial.
\item For a member \(V'\) of \(\mathcal U(B_1)\), take the connected unipotent preimage in
\([H,H]R_H\) of \(V'\). In the semisimple quotient this means the unique connected unipotent
lift through a finite central isogeny, and then the full inverse image through \(R_H\).
Intersect this group with \(D_1\cap\Delta_0\) and take the lattice span. The projection of
this intersection has finite index in \(B_1\cap V'\). Indeed the full preimage in
\([H,H]R_H\) differs from its connected unipotent part by only finitely many components,
coming from the finite isogeny. Its intersection with \(D_1\cap\Delta_0\) surjects onto
\(B_1\cap V'\) by definition. The span projects onto \(V'\) and contains \(U\).
\item The new span lies in \(H\), hence normalizes \(U\), and its intersection with \(D_1\)
is a lattice by construction. Applying the first assertion to the new span shows that its
dimension is \(\dim V'+\dim U\). Starting with a \(V\) the procedure contains \(V\), hence
recovers it by dimension. Both operations preserve inclusions.
\end{itemize}

The restriction to \(B_1\) excludes semisimple twists of infinite order. An element
projecting to a unipotent may differ from its unipotent part by a torus element. In the
indicated derived preimage only a finite central ambiguity remains in the reductive
quotient.

To see that induction applies and to bound the total contribution
of the kernel and quotient, we need the inequalities
\begin{equation}\label{eq:dimension-drop}
s(J)+s(S)\le s(H)\le s(L)-1.
\end{equation}
The first inequality follows from \(J\subset\ker\pi\) and the Levi decomposition. For the
second, choose \(K_L\) containing a maximal compact subgroup of \(H(\R)^0\). The group
\(\Delta\) normalizes \(U\) and preserves its lattice. Hence \(H\) normalizes \(U\) and has
determinant one on \(\mathfrak u\) by algebraic closure and connectedness. Its orbit cannot
be the whole symmetric space of \(L\). Indeed fix \(0\ne v\in\bigwedge^{\dim U}\mathfrak u\)
and use a \(K_L\)-invariant exterior norm on the ambient exterior power. The function
\(gK_L\mapsto\|(\bigwedge^{\dim U}\operatorname{Ad}(g^{-1}))v\|\) is positive and constant
on the \(H\)-orbit of \(K_L\). It tends to zero along \(a_tK_L\) for a split one-parameter
group with \(a_t^{-1}\) contracting \(U\), which exists by Borel--Tits \cite{BT} inside the
reductive group. This also works in the presence of a central torus. A closed orbit of full
dimension would be open and hence the entire connected symmetric space.

\par\smallskip\noindent\emph{Induction on the quotient.}
There are two points to address before applying induction. The group
\(B\) may have torsion and need not be finitely generated. We exhaust
\(B\) by finitely generated subgroups \(B^{(a)}\), letting
\(\pi^{-1}(B^{(a)})\cap\Delta_0\) act on \(\mathcal U(B_1\cap B^{(a)})\)
at stage \(a\).
The complexes and the acting groups increase together and exhaust the bar complexes
for~\eqref{eq:link}, by finite generation of unipotent lattices. Selberg's lemma \cite{Sel}
supplies a torsion-free subgroup \(B'\) of finite index in each \(B^{(a)}\). Now \(B_1\cap
B'\) is normal in \(B'\), and
\[\mathcal U(B_1\cap B')=\mathcal U(B_1\cap B^{(a)})\]
because passage to a finite-index subgroup preserves exactly the same uniform lattice spans.

Over each such \(B'\) the kernel \(D_0\) acts trivially on the link and has homological
dimension at most \(s(J)\), by its free proper action after finite index and the finite
bound upstairs. For \(\Delta'=\pi^{-1}(B')\cap\Delta_0\) the extension
\(1\to
D_0\to\Delta'\to B'\to1\) gives a homology spectral sequence for
the cone with terms
\[
       H_p^{B'}(*,\mathcal U(B_1\cap B^{(a)});H_q(D_0;M)).
\]
Indeed, the projection of the \(B'\)-Borel construction to \(BB'\)
gives a mapping cylinder relative to its source. Pulling back a
fibration model of \(B\Delta'\to BB'\) along the cylinder retraction
gives a fibration over this pair with fiber \(BD_0\). The resulting
pair models the analogous mapping cylinder for \(\Delta'\), since
the action on the link factors through \(B'\). The relative homology
spectral sequence gives the displayed terms.
The cone convention agrees with~\eqref{eq:link}. The induction hypothesis in the adjoint
semisimple group gives \(p\le s(S)\) in nonzero terms. Thus~\eqref{eq:link} vanishes
above~\eqref{eq:vertex-bound}, first for \(\Delta'\), next for the preimage of \(B^{(a)}\)
by finite index, and finally for \(\Delta_0\) by exactness of filtered direct limits.
Another finite-index step returns from \(\Delta_0\) to \(\Delta\).
Retaining the actual dimension of the kernel gives the sharper bound
\begin{equation}\label{eq:kernelbound}
    i\le\hd D_0+s(S)\le s(J)+s(S)
\end{equation}
whenever the vertex contribution is nonzero. The same upper bound
on \(i\) holds if \(H_i(\Delta;M)\ne0\), without a link or a lattice
span assumption. Indeed one repeats the exhaustion, using the
ordinary extension spectral sequence in place of the cone sequence
and the free action of \(B'\) on the symmetric space of \(S_{\rm ad}\).
The discreteness proof for the projection used only that \(\Delta\)
is discrete and that \(H\) is the identity component of its algebraic
closure. Thus the ordinary bound applies to any such torsion-free
\(\Delta\le D\), including \(D\) itself.
The filtration and~\eqref{eq:dimension-drop} give the first
assertion of~\eqref{eq:relative}. The exact sequence of the cone and the action of \(D\) on
the symmetric space give the second. 
\end{proof}

\section{From short elements to unipotent groups}\label{sec:thin}

We return to the thin part. Near a given point the short elements
may have nontrivial semisimple parts as well as unipotent parts.
Their Jordan decompositions give two kinds of vertices in a flag.
For a fixed flag of semisimple directions, the possible unipotent
groups lie in a centralizer. The relative estimate of
Lemma~\ref{lem:rel} will let us account for all of them at once.

\begin{proposition}\label{prop:mixed}
Let \(r\ge2\) and let \(\Gamma<G\) be torsion-free and discrete.
For sufficiently small \(e>0\) and all \(i>n\), the image of
\(H_i(Y_{<e};M)\) in \(H_i(Y;M)\) is contained in the image of
\begin{equation}\label{eq:unipotent-image}
H_i^\Gamma(\mathcal U(\Gamma);M)\longrightarrow H_i(\Gamma;M).
\end{equation}

Consequently at infinite covolume the latter map is surjective in
these degrees.
\end{proposition}
Only the last assertion uses infinite covolume, through
Theorem~\ref{thm:C}.

\subsection{A nerve for the thin part}\label{sec:nerve}

A small displacement need only bring an element close to the
isotropy group. To take logarithms and apply the strong Zassenhaus
lemma in a common frame, we first bring a power of the element
close to the identity.

In the adjoint representation we can shrink a local exponential
chart to a relatively compact \(K\)-conjugation invariant open
identity neighborhood \(\mathcal O\) on which the principal
logarithm exists and takes values in the Lie algebra, and to which
the strong Zassenhaus lemma applies. For all sufficiently small
\(e>0\) each frame \(g\) above \(Y_{<e}\) has
\[
                    g^{-1}\gamma g\in\mathcal O
                         \quad\text{for some }\gamma\ne1.
\]
Indeed displacement at \(K\) tending to zero forces convergence to \(K\) in the sense of
neighborhoods, by compactness of the isotropy and properness. For each \(k\in K\), two among
sufficiently many powers are close enough that a positive power belongs to \(\mathcal O\),
by compactness. The open sets for these powers cover \(K\), and their union contains a
neighborhood of the compact group. The corresponding positive
power of the element witnessing small displacement is still
nontrivial by torsion-freeness.

On the lifted thin part use the cover by \(W_\gamma=\{gK:g^{-1}\gamma g\in\mathcal O\}\)
intersected with that part, \(\gamma\ne1\). It is locally finite since frames over compact
sets form compact sets and \(\Gamma\) is discrete. Normalized distances to relative
complements, capped at one, give the equivariant nerve map.

For each simplex of the nerve the corresponding elements, in a witnessing frame, belong to a
connected nilpotent group. Its connected algebraic closure is nilpotent by the commutator
identities. The torus of such a group is central and the unipotent radical is simultaneously
triangularizable, by the structure theory of linear algebraic groups \cite{Bo}. In
particular the semisimple parts commute with every member. Principal logarithms commute with
change of frame by the matrix functional calculus. On each generalized eigenspace the
logarithm is the sum of the logarithm of the scalar and the finite polynomial logarithm of
the unipotent part. Consequently the semisimple logarithm parts lie in a real space of
commuting semisimple matrices. For an element \(\gamma\) the spectrum and logarithm in the
original frame are independent of the point witnessing membership
in \(W_\gamma\).

These observations will allow us to label the vertices of the
subdivided nerve by subgroups or by spaces of commuting semisimple
elements. Let \(\phi\) denote the resulting equivariant map to the
labelled complex \(\mathcal F\) defined in \secref{toral-flags}.
After passage to the quotient the inclusion factors as
\[
  Y_{<e}\longrightarrow\Gamma\backslash(X\times|\mathcal F|)
              \longrightarrow Y,\qquad [x]\longmapsto[x,\phi(x)]
                                      \longmapsto[x].
\]
With the pulled-back local system, filtration by simplex dimension has first page
\begin{equation}\label{eq:simplex-filtration}
E^1_{p,j}=\bigoplus_{[\sigma],\ \dim\sigma=p}
                         H_j(\Gamma_\sigma;M).
\end{equation}
One can use a lifted locally finite triangulation of \(Y\) in the first factor. Relative
chains for an orbit of \(p\)-simplices are precisely the shifted chains of
\(\Gamma_\sigma\backslash X\) with restricted coefficients. The first differential is the
signed sum of face maps, with transport of representatives. For the filtration below we
group simplices by their flags of toral vertices. This groups the same cellular chains in a
different order.

\subsection{Centralizer dimensions}\label{sec:centralizers}

A chain of toral spaces can be as long as the dimension of its
largest member. The following estimate compensates for this length
by bounding the symmetric dimension of the centralizer.

\begin{lemma}\label{lem:toral} For a nonzero real space \(T\) of commuting semisimple Lie
algebra elements put \(C=Z_G(T)^0\). Then
\begin{equation}\label{eq:centralizer}
s(C)\le n-\dim T+1 .
\end{equation}
\end{lemma}
\begin{proof}
The split and compact parts of a torus reduce the dimension of the
fixed tangent space in different ways. We may work with the algebraic
torus generated by \(\exp T\), since taking its Zariski closure
leaves the centralizer unchanged and its dimension is at least
\(\dim T\). Up to conjugacy its split part of dimension \(s\) lies
in a maximal split torus with Lie algebra \(\mathfrak a\) in the
symmetric tangent space \(\mathfrak p\). Conjugating in the split
centralizer puts the compact part of dimension \(c\) in the base
compact group. The centralizer is then reductive and Cartan-stable.
Its tangent space in the symmetric space consists of the vectors
in \(\mathfrak p\) commuting with the torus.

If \(s=0\), the compact torus acts infinitesimally faithfully on \(\mathfrak p\), which
generates the simple Lie algebra. Choose \(c-1\) independent rotation weights. The circle in
their common kernel fixes the corresponding \(c-1\) real planes as well as the joint fixed
tangent space. Its fixed submanifold is proper and totally geodesic, hence has codimension
at least \(r\) by the index bound of Berndt and Olmos \cite[Theorem~1.1]{BO}. This gives a
loss of at least \(r+2(c-1)\). If the fixed tangent space of the circle is zero, the
codimension estimate follows immediately from \(d\ge r\).

If \(s>0\), a generic split element defines a proper parabolic by its nonnegative roots,
with Levi the split centralizer. Let \(q\ge s\) be the number of omitted simple roots and
\(m\) the dimension of its radical, meaning here the unipotent radical. The split part costs
\(m\) tangent dimensions by the opposite-root decomposition. Let \(c_0\) be the dimension of
the kernel of the compact part on the remaining tangent space. The additional loss is at
least \(2(c-c_0)\). The connected kernel centralizes \(\mathfrak a\), acts in each of the
positive root spaces in the radical and is infinitesimally faithful on their sum. Indeed an
element of the Levi killing the radical kills its opposite by the Killing pairing. The Lie
algebra generated by the two radicals is an ideal, since the Levi normalizes it, and is thus
the whole simple Lie algebra. We will use this faithfulness of the Levi action several
times.

There are at least \(q+r-1\) distinct positive roots in this radical. In addition to the
\(q\) simple roots, start at one omitted node and adjoin neighboring nodes until all have
been used. Each successive sum is a root by the root string rule, as the inner product with
the new node is negative. This works for a nonreduced system as well. Thus
\[
 c_0\le\sum_\beta\lfloor m_\beta/2\rfloor
       \le \sum_\beta(m_\beta-1)\le m-q-r+1
\]
over the radical roots of multiplicities \(m_\beta\). Combining the two losses gives at
least \(r+s+c-1\), proving~\eqref{eq:centralizer}. Finally the normalizer of \(T\) acts
through a finite group on \(T\). It permutes a finite spanning set of weights in the
complexified dual, using a faithful representation. The centralizer is algebraic and has
finitely many components.
\end{proof}

\subsection{The filtration by toral flags}\label{sec:toral-flags}

\begin{proof}[Proof of Proposition~\ref{prop:mixed}]
A vertex of the barycentric subdivision corresponds to a simplex of
the nerve in \secref{nerve}. If some semisimple logarithm parts are
nonzero, we label the vertex by their span \(T\). If all elements
are unipotent, the label is the real algebraic closure \(U\) of
the group they generate. This closure is connected unipotent and
is latticed by the nilpotent lattice theorem. Both labels are
equivariant under conjugation.

The unipotent labels come first in a chain of simplices. Once a
simplex contains an element whose logarithm has a nonzero semisimple
part, so does every larger simplex in the chain.
After suppressing repetitions we obtain flags of the form below.
We define the target complex \(\mathcal F\) to consist of
\emph{all} flags of this form.
\begin{equation}\label{eq:flags}
U_1<\cdots<U_j,\qquad T_1<\cdots<T_l,\qquad [\mathfrak u_j,T_l]=0
                   \quad\text{if }jl>0 .
\end{equation}
Either list can be empty. The \(U\)'s belong to \(\mathcal U(\Gamma)\), the \(T\)'s are
toral spaces as above. For a nested chain in the nerve, a frame
witnessing the largest simplex works simultaneously for every
element of the chain. In that frame the torus of the nilpotent
algebraic group is central, which gives the displayed commutation
relation. We thus obtain the equivariant map on the lifted thin
part and the factorization of \secref{nerve}. The complex has
bounded dimension, and the labels are discrete. Continuity follows
from local finiteness of the cover.

Starting with the pure \(U\)-complex, we filter by the number
\(l\ge1\) of toral vertices. For a fixed orbit of a toral flag
with stabilizer \(E\), the relative contribution
in degree \(i\) is
\begin{equation}\label{eq:toral-cone}
H^E_{i-l+1}(*,\mathcal U(E_1);M),
              \qquad E_1=E\cap Z_G(T_l)^0 .
\end{equation}
Indeed the allowed \(U\)-prefixes form exactly \(\mathcal U(E_1)\). Any connected unipotent
group centralizing \(T_l\) centralizes all its subspaces and lies in the identity component.
The action fixes the individual members of the toral flag. The relative chains are the
augmented chains of these prefixes tensored with the oriented toral simplex modulo its
faces. For the empty prefix the degree is \(l-1\), giving the indicated cone shift. No
orientation permutation occurs.

The group \(E_1\) has finite index in \(E\), so~\eqref{eq:relative} and the finite-index
observation give zero in~\eqref{eq:toral-cone} if \(i>s(Z_G(T_l)^0)+l-1\). This threshold is
at most \(n\) by~\eqref{eq:centralizer} and \(l\le\dim T_l\). This
proves~\eqref{eq:unipotent-image} by the relative exact sequence. In particular in the
absence of nonidentity unipotents the bound at infinite covolume follows from
Theorem~\ref{thm:C}, with no restriction on the coefficient module.
\end{proof}

\section{A radical in a lattice span}\label{sec:span}

Under the group and volume hypotheses of Theorem~\ref{thm:B},
a nonzero class above the threshold gives a nonzero vertex
contribution in the filtration of Lemma~\ref{lem:rel}. What does the resulting dimension bound
on the normalizer \(\Delta\) imply about the unipotent group? The normalizer theorem of Borel and Tits
puts a unipotent group \emph{inside} a parabolic radical. We need
the opposite inclusion, possibly for a different parabolic.

\begin{proposition}\label{prop:span}
Let \(r\ge2\), let \(\Delta<G\) be torsion-free and discrete, and
form \(H,R_H,S,D_0,J\) from \(\Delta\) as in Lemma~\ref{lem:rel}.
Suppose \(R_H\ne1\) and \(\hd D_0+s(S)\ge i>n\).
Then the lattice span \(U\) of \(\Delta\cap R_H\) contains the
unipotent radical of a proper real parabolic \(Q\),
\begin{equation}\label{eq:containment}
                   R_u(Q)\subseteq U .
\end{equation}
\end{proposition}
\begin{proof}
We shall find a nonzero split direction for which every nonzero
weight space in a suitable parabolic radical already lies in the
lattice span. The subgroup \(\Delta\) normalizes \(U\), and
\(\Delta\cap U=\Delta\cap R_H\) is a uniform lattice. At this point
\(U\) might be trivial. By~\eqref{eq:kernelbound} and its proof,
\begin{equation}\label{eq:vertex}
U=\operatorname{span}_{\rm lat}(\Delta\cap R_H),\qquad
                   s(J)+s(S)\ge i>n .
\end{equation}
Let \(R=R_u(J)\). The groups \(U\) and \(J\) are normal in \(H\) by Zariski density of
\(\Delta_0\) and normality of \(D_0\) in \(\Delta_0\). Hence \(U\le R\le R_H\). The first
inclusion uses \(U\le H\), its lattice in \(D_0\), and unipotence. By Levi theory in
characteristic zero we may choose an algebraic Levi of \(H\) containing a Levi torus of
\(J\). Indeed the reductive torus is contained in a Levi after conjugation by the unipotent
radical. This torus lies in the center of the Levi of \(H\), since \(J\) maps trivially to
\(S_{\rm ad}\). Write \(A_0\) for its split part. Thus
\begin{equation}\label{eq:commutators}
s(J)=\dim R+\dim A_0,\qquad
             [H,J]\subseteq U .
\end{equation}
For the bracket assertion, commutators of \(\Delta_0\) with \(D_0\) lie in \(\Delta\cap
R_H\) because the Levi image of \(D_0\) is central. Passing to
Zariski closures gives the asserted inclusion. In particular the
Levi acts trivially on \(\mathfrak r/\mathfrak u\).

We compare the split directions with the unipotent directions
missing from the radical and from the Levi. Since \(R_H\ne1\),
the normalizer theorem of Borel--Tits \cite{BT} gives a proper
parabolic \(P\) with \(H\le P,\ R_H\le N=R_u(P)\). Its Levi \(L\)
can be taken to contain our Levi of \(H\). Let \(B=A_0 A_S\),
where \(A_S\) is a maximal real split torus of \(S\), and extend
it to a maximal split torus \(A\) of \(L\), also maximal in \(G\).
If \(n_L^+\) and \(n_S^+\) denote the dimensions of maximal
unipotents in \(L\) and \(S\), then
\begin{equation}\label{eq:deficit}
n=\dim N+n_L^+,\qquad
   \dim B>(\dim N-\dim R)+(n_L^+-n_S^+).
\end{equation}
The inequality follows from~\eqref{eq:vertex}--\eqref{eq:commutators} and \(s(S)=n_S^++\dim
A_S\) by Iwasawa decomposition. The two split tori have finite intersection. Choose positive
roots of \(L\) by a small regular perturbation of a point of \(\operatorname{Lie} B\)
regular for all nonzero restricted \(B\)-weights of \(L\). The positive nilpotent subalgebra
\(\mathfrak n_S^+\) defined by this point lies in \(\mathfrak n_L^+\), and both are
\(B\)-stable.

By~\eqref{eq:deficit} there is \(0\ne Z\in\operatorname{Lie} B\) annihilating all weights on
\begin{equation}\label{eq:missing-weights}
\mathfrak n/\mathfrak r
                    \quad\text{and}\quad
                     \mathfrak n_L^+/\mathfrak n_S^+ .
\end{equation}
Indeed the number of linear conditions is bounded by the sum of the two dimensions.
By~\eqref{eq:commutators} all nonzero \(Z\)-weight spaces of \(\mathfrak n\) are in
\(\mathfrak u\). The Lie subalgebra \(I\) they generate is an ideal in \(\mathfrak n\),
since the zero-weight part normalizes the generators. It is nonzero. Otherwise \(Z\) would
centralize \(\mathfrak n\), hence would vanish by the faithfulness argument in
\secref{centralizers}.

We enlarge \(I\) to a nonzero \(\mathfrak l\)-invariant ideal \(I'\) of \(\mathfrak n\)
still inside \(\mathfrak u\). All the nonzero \(Z\)-weight spaces of \(\mathfrak l\) lie in
\(\mathfrak s\). Indeed for each \(B\)-weight nonzero on \(Z\), the full weight space or its
opposite is in the positive algebra by the choice of chamber. On the positive
side~\eqref{eq:missing-weights} gives equality with the corresponding space of \(\mathfrak
s\). The equality on the other side follows from equality of opposite multiplicities within
each reductive algebra.

The Lie subalgebra \(\mathfrak l_1\) generated by the nonzero \(Z\)-spaces of \(\mathfrak
l\) is an ideal of \(\mathfrak l\), since the zero-weight part of \(\mathfrak l\) normalizes
these generators. We sum the translates of \(I\) by the connected
subgroup with Lie algebra \(\mathfrak l_1\). Each translate is an
ideal of \(\mathfrak n\) contained in
\(\mathfrak u\), because \(\mathfrak l_1\subseteq\mathfrak s\) and the Levi of \(H\)
normalizes \(U\). This sum \(I'\) is stable under \(\mathfrak l_1\) and under the
centralizer of \(Z\) in \(\mathfrak l\), which normalizes both \(I\) and \(\mathfrak l_1\).
These two Lie algebras span \(\mathfrak l\).

To see why \(I'\) contains a full radical, consider the parabolic
grading in which the omitted simple nodes have degree one. After
complexification we fix a Cartan containing \(A\) and a positive
system adapted to \(P\). The positive nilpotent algebra is generated
by its simple root vectors. In a bracket word of positive degree,
the brackets with degree-zero positive
generators may be pushed onto the degree-one letters by Jacobi. Thus \(\mathfrak n_{\mathbb
C}\) is generated by the Levi modules of the omitted simple root vectors. Each such module
is irreducible. Its generating vector is a weight vector killed by the negative simple Levi
root vectors, and its weight space in the adjoint algebra is one-dimensional. Complete
reducibility proves the assertion.

If \(Z\) kills all these modules then it kills \(\mathfrak n\), already excluded. Hence
\(I'_{\mathbb C}\) contains a whole such module. Since it is a parabolic ideal, it contains
every positive root space whose root uses this omitted node, by the simple bracket words.
Their sum is the radical of the corresponding maximal complex
parabolic. To descend to the reals we add the conjugate radical
if necessary. Both parabolics contain \(P_{\mathbb C}\) and are
standard for the chosen Borel. The sum of their radicals is the
radical of their intersection, a proper conjugation-stable parabolic.
This proves~\eqref{eq:containment}.
\end{proof}

\subsection{The normalizer inequality}\label{sec:normalizer}

\begin{lemma}\label{lem:loss}
Under the hypotheses of Proposition~\ref{prop:span}, write \(b=\dim B\). Then
\begin{equation}\label{eq:normalizer}
\delta=(\dim N-\dim U)+(n_L^+-n_S^+),\qquad i-n\le b-\delta,\qquad b\le r-1.
\end{equation}
\end{lemma}
\begin{proof}
In~\eqref{eq:deficit} we counted \(\dim R\). To replace it by \(\dim U\) we need to control
the projection of \(D_0\) to the torus of \(J\).

The Levi torus of \(J\) acts on \(\mathfrak u\) with finite kernel. A positive-dimensional
connected torus acting trivially would centralize \(R_u(Q)\) in~\eqref{eq:containment}, so
would lie in \(Q\), the normalizer of that radical. Such a torus
lies in a Levi of \(Q\), contradicting the faithfulness argument
in Lemma~\ref{lem:toral}.

In the quotient of \(D_0\) in the Levi, restrict to this torus after finite index. Its image
is discrete. Indeed the eigenvalues on \(\mathfrak u\) of a group element are those of its
torus projection. For instance filter \(\mathfrak u\) by its intersections with the lower
central series of \(\mathfrak r_H\), on whose graded pieces \(R_H\) acts trivially. These
eigenvalues are also those of integral lattice automorphisms on the rational lower central
quotients of \(U\) taken together. On a compact subset of the torus there are only finitely
many possible monic integral characteristic polynomials, by bounds on their coefficients.
The finitely many eigenvalue lists and finite kernel then give only finitely many torus
elements.

The kernel of the torus projection is a lattice in \(U\), since \(\Delta\cap R_H\) has span
\(U\) and all its elements lie in \(D_0\). A discrete subgroup of a real torus is virtually
free abelian of rank at most the split dimension, by projecting off
its compact part. The extension spectral sequence over a free abelian
subgroup of finite index in that image, followed by the finite-index
argument of \secref{conventions}, gives
\[
              \hd D_0\le\dim U+\dim A_0 .
\]
The hypothesis \(i\le\hd D_0+s(S)\) now gives
\(i\le\dim U+\dim A_0+s(S)=n+b-\delta\).
For the upper bound on \(b\), if \(B=A\) the weight sum on the
nonzero space \(\mathfrak u\subset\mathfrak n\) is positive on an interior chamber element.
This contradicts preservation of lattice determinant by \(H\). This
proves~\eqref{eq:normalizer}.
\end{proof}

Why do we need the sharper estimate once we have found a radical?
The next example shows that even a lattice preserved by a nontrivial
split element can meet the only available radical in too small a
subgroup.

\begin{example}[An irrational radical]\label{ex:irrational}
In \(\mathfrak{sl}_4(\R)\) put
\[
 A=E_{12},\quad B=E_{23},\quad C=E_{13},\quad F=E_{14},
 \qquad \mathfrak u=\langle A,B,C,F\rangle_{\R}.
\]
The only nonzero basic bracket up to sign is \([A,B]=C\).
For \(s=\sqrt2\) set
\[
 x=\exp(A+B),\quad y=\exp(s(A-B)),\quad z=\exp(-2sC),\quad w=\exp F .
\]
The relation \([x,y]=z\) gives ordered words \(x^m y^n z^k w^h\),
whose four entries in the indicated positions are
\[
       (m+sn,\ m-sn,\ (m^2-2n^2)/2-s(mn+2k),\ h).
\]
Projection to the first two coordinates gives a plane lattice, and the
kernel is a lattice in the two-dimensional center. Reducing first in
the plane and then in the center proves discreteness and uniformity
in \(U=\exp\mathfrak u\). Yet the full first-row radical meets this
lattice only in \(\langle z,w\rangle\), since \(m-sn=0\) forces
\(m=n=0\).

No other full parabolic radical lies in \(U\).
For a line radical the image line would lie in the first two coordinates.
A nonzero second coordinate would allow a nonzero \(24\)-entry.
A hyperplane radical has total image of dimension three.
A two-plane radical is abelian of dimension four, and finer flags have
radical dimension at least five.

Even a split diagonal element can preserve this lattice. Put
\(q=3+2\sqrt2\). Conjugation by
\(\operatorname{diag}(q^{1/4},q^{-3/4},q^{1/4},q^{1/4})\)
scales \(A,B\) by \(q,q^{-1}\), respectively, and fixes \(C,F\).
It sends \(x,y\) to \(x^3 y^2 z^{-3},x^4 y^3 z^{-6}\), respectively.
The induced plane matrix has determinant one. For the group generated
by this element and the lattice, \(b=1\) and
\(\delta=6-4-0=2\). The strict inequality \(\delta<b\) in~\eqref{eq:normalizer} fails.
\end{example}

\section{Rationality inside the Lie algebra of the lattice}\label{sec:rationality}

In Example~\ref{ex:irrational} the first-row radical is defined over
the reals, but its Lie algebra is irrational for the lattice. The
example fails the strict inequality \(\delta<b\) implied
by~\eqref{eq:normalizer} when \(i>n\). We use this inequality to find
a radical whose intersection with the lattice is uniform. We retain
the groups \(U,H,S,B\) of
\S\S\ref{sec:incidence}--\ref{sec:span}.

\begin{lemma}[Descent]\label{lem:descent}
Under the hypotheses of Proposition~\ref{prop:span}, \(\mathfrak u\)
contains the nilradical of a proper real parabolic that is
\emph{rational as a subspace of \(\mathfrak u\)} for
\(\Lambda=\Delta\cap U\).
\end{lemma}

For the descent proof in \S\S\ref{sec:rationality}--\ref{sec:remaining} we specify when we
work over the reals. Otherwise the Lie algebras are complexified, with the same lower-case
letters. The complexification of the real simple algebra is either simple or a sum of two
isomorphic simple algebras exchanged by real conjugation. A radical in just one complex
factor is allowed, taking the other whole factor in the parabolic.

\subsection{Conjugating inside the lattice span}\label{sec:conjugation}

There are only finitely many ambient parabolic radicals to consider.
Indeed, triangularization gives a Borel \(\mathfrak b\) such that
\(\mathfrak u\subseteq\mathfrak b^\perp\). If a parabolic \(\mathfrak p\) has \(\mathfrak
p^\perp\subseteq\mathfrak u\), taking Killing orthogonals gives \(\mathfrak
b\subseteq\mathfrak p\). Here \(\mathfrak p^\perp\) is its nilradical.
The sum of any collection of these radicals is again a radical, by taking the
union of the marked nodes (the omitted simple nodes). Let \(\mathfrak v_*\) be the sum of
them all, nonzero by~\eqref{eq:containment}. Ordinary conjugation for the real form permutes
the summands. Thus the sum is real, and its parabolic \(P_*\) is real by normalization. Each
of the finitely many radicals is preserved by the connected algebraic group \(H\), since
\(H\) preserves their set. For any one of them \(\mathfrak v\), with parabolic \(\mathfrak
p=\mathfrak l\ltimes\mathfrak v\), we have
\[
     \mathfrak u=\mathfrak w\ltimes\mathfrak v,\qquad
     \mathfrak w=\mathfrak u\cap\mathfrak l.
\]
Indeed \(\mathfrak u\subset\mathfrak p\) and contains the kernel of the Levi projection. If
\(x=\ell+v\in\mathfrak u\) with \(v\in\mathfrak v\), then \(\ell=x-v\) also belongs to
\(\mathfrak u\). A Levi of \(P_*\) may be chosen to contain the reductive Levi of \(H\), by
conjugacy into a Levi. The analogous choice is available over the reals for every real
parabolic under consideration.

Let \(\sigma\) be an arbitrary automorphism of \(\mathbb C/\mathbb Q\), acting
semilinearly in a rational basis of \(\mathfrak u\). Brackets are rational, so \(\sigma\)
preserves ideals as a family, carries derivations to derivations by conjugation, and
preserves dimension. Also
\begin{equation}\label{eq:rational-action}
\mathfrak h_{\rm act}=
          \operatorname{ad}(\mathfrak h)|_{\mathfrak u}
                 \quad\text{is defined over }\mathbb Q.
\end{equation}
Indeed the action of \(\Delta_0\) on the Malcev algebra is rational. The Zariski closure of
rational matrices is defined over \(\mathbb Q\) by solving for the vanishing polynomials
degree by degree. Algebraic group images are closed, and \(\Delta_0\) is Zariski dense in
\(H\). Taking Lie algebras gives~\eqref{eq:rational-action}. In particular, a tensor
description of the action on an invariant subspace transports to its conjugate for the
\emph{same} acting Lie algebra. We make no claim that the ambient embedding of \(\mathfrak
u\) is rational.

It suffices to find a nonzero radical \(\mathfrak v\subset\mathfrak u\) for which every
\(\sigma\mathfrak v\) is an ambient parabolic radical. Their sum is then a radical and is
rational in \(\mathfrak u\), as is seen in reduced echelon coordinates using the fixed field
\(\mathbb Q\). Ordinary real conjugation is one of these automorphisms in the chosen basis.
The normalizer of the sum therefore gives a proper real parabolic. There is no requirement
that the starting radical itself be real.

\subsection{Weights of the normalizer}\label{sec:weights}

Let \(n^+_S\) still denote the \emph{real} maximal unipotent dimension. We have
\[
   \delta=n-\dim\mathfrak u-n^+_S < b\le r-1 .
\]
By~\eqref{eq:normalizer} we may repeat the weight count
in~\eqref{eq:deficit}--\eqref{eq:missing-weights}, now with
\(\mathfrak u\) in place of \(\mathfrak r\). This gives \(0\ne
Z\in\operatorname{Lie}B\) killing every missing weight. To use
this real dimension count after complexification we express it
independently of the choice of positive roots. For a semisimple
operator \(Z\), let \(m_Z(E)\) be the sum of the dimensions of the
eigenspaces on \(E\) corresponding to nonzero eigenvalues. Then
\begin{equation}\label{eq:balance}
\tfrac12 m_Z(\mathfrak g)
           = m_Z(\mathfrak u)+\tfrac12 m_Z(\mathfrak s).
\end{equation}
Indeed, opposite root spaces in a reductive algebra have equal
dimension and opposite \(Z\)-weights. The choice of positive roots
in \secref{span} counts one member of each pair. The same equality
holds after complexification.

In particular take a \(B\)-stable maximal positive nilpotent algebra of the complex
\(\mathfrak s\) and put
\[
   \mathfrak m=\mathfrak u+\mathfrak s^+_{\mathbb C},\qquad
   \delta_{\rm abs}=N_{\mathfrak g}-\dim\mathfrak m ,
\]
where \(N_{\mathfrak g}\) counts the positive complex roots in all factors. This sum is a
unipotent algebra, by the unipotent extension property, and is direct as vector spaces. In
\emph{any} \(B\)-stable positive nilpotent algebra of \(\mathfrak g\) of dimension
\(N_{\mathfrak g}\) containing it, every nonzero \(Z\)-weight space of that nilpotent
algebra is in \(\mathfrak m\), by~\eqref{eq:balance}. Such choices can be made with any
invariant partial flags in the matrix cases by simultaneous triangularization and
diagonalizing the torus along the flags.

We will also need to know where the nonzero weights can occur
once we have removed the largest radical contained in the span.
For this purpose we return to the real Levi decomposition.

\begin{lemma}\label{lem:alternative}
Consider the maximal sum \(\mathfrak v_*\). Use a real Levi \(L_*\) containing the chosen
Levi of \(H\) and put \(\mathfrak w_*=\mathfrak u\cap\mathfrak l_*\). If \(Z\) is not
central in \(\mathfrak l_*\), a simple factor of its derived algebra is contained in
\(\mathfrak s\) and the projection of \(\mathfrak w_*\) there is zero. 
\end{lemma}
\begin{proof}
The weights of \(\mathfrak v_*\) occur with their opposites in
the ambient algebra. Cancelling their contributions
in~\eqref{eq:balance} leaves an equality in the Levi. We shall
write it as the vanishing of a sum of two nonnegative terms.

Both \(B\) and \(S\) preserve \(\mathfrak w_*\), since they lie in
\(L_*\) and preserve \(\mathfrak u\). In \(L_*\) let \(W_*\) have
Lie algebra \(\mathfrak w_*\). If this algebra is nonzero,
Borel--Tits gives a parabolic with radical \(N'\supset W_*\) and
a Levi containing \(B,S\). If \(W_*=1\) we take \(N'=1\).
Writing \(\mathfrak l'\) for the new Levi, we obtain
\[
 \big(m_Z(\mathfrak n')-m_Z(\mathfrak w_*)\big)
 +\tfrac12\big(m_Z(\mathfrak l')-m_Z(\mathfrak s)\big)=0.
\]
Both differences are nonnegative by inclusion, so both vanish.
Thus~\eqref{eq:balance} in \(L_*\) places every nonzero
\(Z\)-space of \(\mathfrak
n'\) in \(\mathfrak w_*\) and every such space of the new Levi
in \(\mathfrak s\).

If there were a nonzero \(Z\)-space in \(\mathfrak n'\), the ideal argument
following~\eqref{eq:missing-weights} in this reductive group would put a nonzero parabolic
radical of \(L_*\) in \(\mathfrak w_*\). Adding \(\mathfrak v_*\) contradicts maximality.
Thus \(Z\) centralizes \(\mathfrak n'\). On every simple factor on which \(N'\) is
nontrivial its component is zero by the faithfulness argument in Lemma~\ref{lem:toral}. In
each other factor where it is noncentral, its nonzero spaces generate the factor and belong
to \(\mathfrak s\). This also covers a real simple factor whose complexification has two
factors.
\end{proof}

\section{Parabolic gradings and their conjugates}\label{sec:gradings}

Before comparing conjugate ideals, consider the case \(r=2\).
By~\eqref{eq:normalizer}, \(\delta=0\). Both summands of
\(\delta\) are nonnegative, so \(U=N\) is itself a full real parabolic radical. This proves
Lemma~\ref{lem:descent} in that rank. In what follows \(r\ge3\), so the absolute type of
each simple factor has rank at least three.

In this section a mark is called \emph{contained} if the radical of the corresponding
maximal parabolic lies in \(\mathfrak u\). We use a Borel as in \secref{conjugation}. A set
of contained marks gives a contained radical by summation. To prove
descent we must recognize a field conjugate of such a radical inside
the ambient algebra. Its nilpotence class gives little information
about its position. For many markings we can recover that position
from the action of derivations.

\subsection{The degree-zero extension}\label{sec:extension}

A parabolic radical is the positive part of a grading. Conjugating
the grading gives a derivation on the lattice span, whereas we need
a grading of the ambient algebra. We first ask how much of a
derivation on the span comes from the ambient Levi.

In each complex simple factor let \(D\) be a nonempty set of marked
nodes giving a radical in \(\mathfrak u\). With two factors we use
corresponding sets under real conjugation on parabolic types. Indeed,
we may choose conjugate parabolics and adapt the positive systems to
them, using a Borel containing the given unipotent algebra in one
factor and its conjugate in the other.

Let \(\mathfrak v\) be the sum of these radicals. The grading element
\(E\) takes value one on the marked simple roots and zero on the
others, and acts by brackets. Its positive part is \(\mathfrak v\)
and its kernel in \(\mathfrak u\) is \(\mathfrak w\). The grading
of each individual mark and that of each factor also preserve
\(\mathfrak u\). Let
\[
     m=\theta(E),\qquad j_i=\langle\theta,\alpha_i^\vee\rangle ,
\]
where \(\theta\) is the highest root of a factor. Denote the eigenspaces of
\(\operatorname{ad}E\) on the ambient algebra by \(\mathfrak g_a\). The filtration on
\(\mathfrak u\) has terms \(\mathfrak u\cap\bigoplus_{a\ge p}\mathfrak g_a\).

\begin{lemma}[Extension of the degree-zero part]\label{lem:grading} If \(m\ge j_i+1\) for
every marked node then every derivation of \(\mathfrak u\) preserves \(\mathfrak v\) and the
filtration by decreasing degree. If all inequalities are strict, its degree-zero part is the
action of a unique element of the ambient Levi on \(\mathfrak u\).
\end{lemma}
\begin{proof}
The homogeneous components of a derivation are themselves derivations.
For the first assertion we must rule out components of negative
degree. Under the strict inequalities we must also identify those
of degree zero. On restriction to a factor radical, projection to
the same ambient simple factor gives a 1-cocycle with values in the
adjoint module. Kostant's nilradical cohomology theorem
\cite[Theorem~5.14]{Ko} for the positive radical gives the highest
Levi weights \(s_i(\theta+\rho)-\rho\), one for each marked node, where
\(s_i\) denotes simple reflection and \(\rho\) is half the sum of the positive roots. Since
the Levi roots have degree zero, the entire corresponding modules have degrees \(m-j_i-1\).
This uses the positive nilradical convention, with degree zero cohomology consisting of
highest vectors for the radical.

Any cross projection between factors kills the commutator of the source and centralizes the
other radical, by applying the derivation identity to the two commuting radicals.

The centralizer of a radical in its simple factor is its center. Indeed it is in the
normalizing parabolic, its Levi component acts trivially on degree one and hence on the
whole radical, and this action is faithful by the opposite-radical argument. Its center is
the top layer. One proof is to note that the center is graded and Levi-stable, and any
nonzero homogeneous central piece contains a vector killed by all positive simple operators,
necessarily a highest-root vector. The top layer is central. Thus cross terms have degree
\(m-1\), since the abelianization of a factor radical is its degree-one layer.

Components of degree below \(-1\) vanish on the degree-one generators and on \(\mathfrak
w\). In degree \(-1\) the cocycle in each factor is inner by \cite{Ko}, represented by a
\(y\) of degree \(-1\). Its values on degree one must lie in the projection of \(\mathfrak
w\), a unipotent algebra of the Levi. These values pair to zero with \(E\) under the Killing
form, by nilpotence and commutation with the grading. With the convention
\(\operatorname{ad}y(x)=[y,x]\), invariance gives
\[
     0=\langle[y,x],E\rangle=\langle y,[x,E]\rangle
                           =-\langle y,x\rangle\qquad(x\in\mathfrak g_1).
\]
Nondegeneracy of the pairing between degrees \(-1\) and \(1\) gives \(y=0\). This proves the
first assertion. In the strict case \(m\ge2\), and degree zero on \(\mathfrak v\) is
likewise inner with representative in the Levi. Let \(D_0\) be the degree-zero component and
\(a\) its Levi representative on \(\mathfrak v\). For \(w\in\mathfrak w\), the difference
\(D_0 w-[a,w]\) lies in the Levi and centralizes \(\mathfrak v\) by the derivation identity,
so vanishes. In particular \(a\) normalizes \(\mathfrak w\), and its uniqueness follows from
the same faithfulness. This proves the lemma.
\end{proof}

\subsection{Comparing the two gradings}\label{sec:comparison}

Assume strictness for \(D\). We compare the original grading with
its conjugate one mark at a time. Let \(E_i\) be the grading of an
individual marked node in one factor and fix \(\sigma\) as in
\secref{rationality}. For each \(\sigma
E_i\sigma^{-1}\) on \(\mathfrak u\), Lemma~\ref{lem:grading}
realizes its degree-zero part relative to \(E\) by a Levi element
\(F_i\). The same holds for sums. Passing to the associated graded
preserves commutativity, semisimplicity and all the joint
multiplicities on \(\mathfrak
u\), since the invariant filtration splits into joint eigenspaces.
By faithfulness on \(\mathfrak v\) and Jordan decomposition the
\(F_i\) commute and are semisimple in the Levi.

These elements lie in a common Levi Cartan. Each is integral on roots in \(\mathfrak v\) with
nonnegative values there. All other root values are integral as well, since the Levi acts
faithfully on \(\mathfrak v\), and its root vectors change one occurring weight into
another. Each \(F_i\) may separately be made dominant by the Levi Weyl group, as may any
nonnegative integral sum. Indeed a Levi Weyl element permutes the roots of the radical. Once
the Levi labels are dominant, nonnegativity on the radical gives dominance on all the other
nodes. Whenever changing Levi coordinates we move \(\mathfrak u\) and the conjugate ideal
with them. The original marked radicals and their gradings are preserved. We do not need
simultaneous dominance. For any such grading the maximum on \(\mathfrak v\) in each factor
is its dominant highest-root value. It bounds all its positive degrees on the Levi as well.

We explain the factor issue when there are two copies. Group the \(F_i\) according to their
\emph{source} factor and call the two sums \(F^{(1)},F^{(2)}\). On \(\mathfrak u\) no joint
weight is positive for both and each sum is nonzero. On any ambient simple factor where a
sum is nonzero it is nonzero on the radical by faithfulness. On the center of the factor
radical the total \(F=F^{(1)}+F^{(2)}\) need not a priori be scalar. The following argument
separates the two sums without assuming this.

On the roots \(\beta\) of \(\mathfrak v\) in that ambient factor we have
\begin{equation}\label{eq:separation}
\beta(F^{(1)})\ge0,\quad\beta(F^{(2)})\ge0,\quad
             \beta(F^{(1)})\beta(F^{(2)})=0.
\end{equation}
The following observation replaces an analysis of the individual
representations on the center.

\begin{lemma}\label{lem:separate}
In an irreducible diagram other than \(A\), suppose that \(D\)
contains a node of highest-root coefficient at least two, or contains
at least two nodes. For each node \(j\), the positive roots involving
\(j\) and at least one member of \(D\) span the real vector space generated by all roots.
\end{lemma}
\begin{proof}
We recover simple roots by taking differences along a chain of
positive roots. Choose \(i\in D\). The sum of the simple roots along the path
from \(i\) to \(j\), including the endpoints, is a root by the root
string rule. From this root one can reach \(\theta\) by adding one
simple root at a time. Indeed a positive root vector killed by all
positive simple operators would already be a highest vector in the
adjoint representation. Every root along this ascent belongs to the
specified set. Taking consecutive differences gives all simple roots
off the path and every simple root on it of highest-root coefficient
at least two.

In the non-\(A\) diagrams the nodes of coefficient one are leaves,
as seen from the highest roots. If \(i\) has coefficient at least two,
only \(j\) could still be missing, and the path sum recovers it.
The same argument works if \(j\) has coefficient at least two or
\(i=j\). Otherwise choose a second mark \(i'\ne i\).
The path from \(i'\) to \(j\) omits the leaf \(i\), so the ascent from
that path supplies \(\alpha_i\), and the first path sum supplies
\(\alpha_j\).
\end{proof}

All applications of~\eqref{eq:separation} below satisfy this
hypothesis. If the first sum is nonzero in a factor, make it dominant
there by a Levi Weyl element, moving the second sum with it. Choose
a node \(j\) where the first has positive label. The second vanishes
on the spanning set of Lemma~\ref{lem:separate}, hence on that factor.
Thus the two sums occur on separate factors. Nonnegativity on radical
roots and faithfulness then put every constituent on its matched factor.

We can now compare the dimensions of the layers one factor at a
time. For a single mark \(i\) let \(h=\theta(E_i)\), and make
\(F_i\) dominant in its matched factor. Its height is \(h\) since
the maximum on \(\mathfrak u\) is unchanged, the highest root is in
\(\mathfrak v\), and the action on \(\mathfrak w\) is the Levi
action. For a dominant integral label \(f\) on simple roots write
\[
 c_j(f)=\#\{\beta>0:\beta(f)=j\},\qquad
 c_j(f;D)=\#\{\beta>0:\beta(f)=j,\ \beta(E)>0\}.
\]
For \(j=1,\ldots,h\) we necessarily have
\begin{equation}\label{eq:layers}
c_j(F_i;D)\le c_j(E_i)\le c_j(F_i).
\end{equation}
Every root counted on the left occurs in the radical, whereas
the count on the right includes every ambient root space with the
given eigenvalue. Let \(d(f)=\sum_{a>0}c_a(f)\). If
\(d(F_i)=d(E_i)\), summing over the positive degrees shows that
every inequality on the right is an equality.

Why does equality identify the conjugate ideal itself? Consider
the sum \(V_i\) of the radicals for corresponding individual marks
in the factors. We require \(h\ge j_i+1\), so \(V_i\) and
\(\sigma V_i\) are invariant under
all derivations by the first part of Lemma~\ref{lem:grading}. In particular \(\sigma V_i\)
is graded by \(E\). It is precisely the positive part on \(\mathfrak u\) of the sum of the
conjugate individual gradings. Taking the associated graded for \(E\) gives the positive
part of the sum of the corresponding \(F_i\) on \(\mathfrak u\). Since \(\sigma V_i\) is
already graded, this is equality of subspaces in the grading splitting. Thus if the right
inequalities in~\eqref{eq:layers} are equalities in all positive degrees, \(\sigma V_i\) is
the full positive radical of an ambient grading. In detail, if \(T\) is the sum of the
conjugated gradings, the projector onto its positive eigenspaces is
\[
                    1-\prod_{a=1}^{h}(1-T/a).
\]
It preserves the filtration, as does the complementary projector. Thus formation of its
image commutes with passage to the associated graded. Invariance under \(E\) puts that
graded image back in the original splitting. In the two-factor case equality on the right
of~\eqref{eq:layers} for the two corresponding labels exhausts the positive spaces
separately, since each operator is supported on its matched factor.

\subsection{The root comparisons}\label{sec:roots}

In each diagram other than type A we begin, whenever possible,
with a single contained node satisfying \(\theta_i>j_i+1\), where
\(\theta_i\) is its coefficient in \(\theta\). In the two-factor
case we always include the matching node.

\paragraph{Classical nodes of height two.} The relevant ranges are
\(2\le p<l\) in \(C_l\), \(3\le p\le l\) in \(B_l\), and
\(3\le p\le l-2\) in \(D_l\). The comparison also applies
to \(p=2\) in types \(B\) and \(D\) when another marked node is used to obtain strictness
for \(D\). The original label has coordinates \((1^p,0^{l-p})\)
in the \(e_i\) model. Our simple roots are \(e_i-e_{i+1}\) along
the chain, ending in \(e_l\) for \(B_l\), \(2e_l\) for
\(C_l\), and the two branches \(e_{l-1}\pm e_l\) for \(D_l\). For these choices the highest
roots in types \(B,D\) are \(e_1+e_2\), with only \(j_2=1\) nonzero. In type \(C\) the
highest root is \(2e_1\), with only \(j_1=2\) nonzero. Thus the stated ranges give
strictness for the singleton marks, apart from the indicated \(p=2\) case in types \(B,D\).
The layer of degree two has size \(\binom{p+1}2\) in type \(C\) and \(\binom p2\) in types
\(B\) and \(D\).

A dominant label of height two in type \(C\) has first coordinate 1 and the differences are
integral, so it is \((1^q,0^{l-q})\). In type \(B\) the sum of the first two coordinates is
2, giving that same pattern or \(2e_1\), the latter impossible since there is no degree one.
In type \(D\) the first two also sum to 2, coordinates are all integral or all half-integral
and only the last sign is free. Besides the preceding possibilities we get
\((3/2,1/2,\ldots,1/2,\pm1/2)\). We can change the final sign for this comparison because
the mark \(p\) is at most \(l-2\), and we may weaken the left side of~\eqref{eq:layers} to
use just that mark.

In the integral pattern, \(q<p\) fails the right comparison at degree two. For \(q>p\)
already the old degree-two roots together with \(e_i+e_j\) for \(i\le p<j\le q\) exceed the
left allowance. Equality \(q=p\) gives the full radical.

In the half-integral pattern all \(l-1\) roots of degree two use coordinate 1 and already
occur in the old radical. Thus \(l-1=\binom p2\), so \(p\ge4\).
Here the dimension count alone leaves a possibility, which we
exclude by comparing bracket ranks. We may assume the final sign
is positive, interchanging the two spin coordinates in the diagram
if necessary. The root vector
for \(e_2+e_{p+1}\) belongs to the conjugate ideal by the graded identification
after~\eqref{eq:layers}. Its bracket with the whole positive part of this half-integral
grading has rank at most two. The degree-one roots are \(e_1-e_j\) and \(e_i+e_j\) with
\(2\le i<j\), and only the two differences with \(j=2,p+1\) contribute.

In the original orthogonal radical every noncentral vector has bracket rank at least
\(p-1\). Indeed its degree-one part belongs to \(A\otimes W\), \(\dim A=p\), with bracket
\((a\otimes x,b\otimes y)\mapsto (x,y)a\wedge b\) into \(\bigwedge^2 A\), by the orthogonal
block matrices. Contracting a nonzero tensor against a suitable
\(y\) and varying \(b\) gives the stated lower bound. The chosen
vector has nonzero bracket with the root vector for \(e_1-e_{p+1}\),
also in both positive parts. Since conjugation preserves bracket
rank, the two bounds are incompatible.

\paragraph{Exceptional types.}
For \(F_4\) take the first two roots long. For \(E_l\) use the path
\(1,\ldots,l-1\) and attach \(l\) to \(3\). We give the short
dimension comparison in detail. Only four labels of larger dimension
will require a layer count.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lclll@{}}
\toprule
Type & \(\theta\) & Strict nodes & \(d(E_i)\) in node order & Pairs by height\\
\midrule
\(F_4\)& \(2342\)& \(2,3,4\)& \(15,20,20,15\)& \(4:14\)\\
\(E_6\)& \(123212\)& \(2,3,4\)& \(16,25,29,25,16,21\)& \(2:15\)\\
&&&& \(3:12,14,16,25,45,56\)\\
\(E_7\)& \(2343212\)& \(2,3,4,5,7\)& \(33,47,53,50,42,27,42\)& \(3:16,56,67\)\\
&&&& \(4:15,17,26,46,57\)\\
\(E_8\)& \(24654323\)& \(1,\ldots,6,8\)& \(78,98,106,104,97,83,57,92\)& \(4:17\)\\
&&&& \(5:16,18,67,78\)\\
&&&& \(6:12,15,27,57,68\)\\
\bottomrule
\end{tabular}
\caption{Highest roots in simple coordinates, strict singleton marks
and dimensions. In the last column \(h:ij\) means that the two
distinct nodes \(i,j\) have coefficients summing to \(h\).}
\label{tab:exceptional}
\end{table}

The only nonzero \(j_i\) is one at node \(1,6,1,7\), respectively,
by pairing the displayed roots with the simple coroots. If no
strict singleton is contained but at least two marks are contained,
they include a coefficient-one node in \(E_6\) or \(E_7\).
Pairing such a node with any other contained mark gives a strict
total grading, so we can test the coefficient-one node alone. All possible
height-one labels in the diagram have the same dimension. This
settles the multiple markings still at issue.

For a strict singleton \(i\), the height of \(f=F_i\) is \(\theta_i\).
The dimension \(d(f)\) is the number of positive roots minus the
positive root count of the diagram left after deleting
\(\operatorname{supp} f\). The counts for \(A_s,B_s,C_s,D_s\) are
\(s(s+1)/2,s^2,s^2,s(s-1)\), respectively, and those for the four
rows of Table~\ref{tab:exceptional} are \(24,36,63,120\).
There are at most two distinct nodes in the support since the three
smallest coefficients sum to more than the largest. Repeating a
node raises the height without changing the dimension. For clarity,
the dimensions of the pairs in the last column, in the displayed
order within each height, are
\[
\begin{array}{c|l}
 F_4 & 20\\
 E_6 & 24\quad /\quad 26,29,26,29,26,26\\
 E_7 & 43,43,48\quad /\quad 50,48,52,52,52\\
 E_8 & 90\quad /\quad 99,99,84,99\quad /\quad 99,105,104,99,104 .
\end{array}
\]
For example, deleting \(6,7\) in \(E_7\) leaves \(A_5\), giving
\(63-15=48\). Comparing all supports of total coefficient at most
\(\theta_i\) (an overestimate allowing repetitions) leaves just
\[
\begin{array}{c|c|c|c}
 & i & d(E_i)& \operatorname{supp} f\text{ with }d(f)>d(E_i)\\ \hline
 E_7 &2&47&4,\ 67\\
 E_8 &5&97&2\\
 E_8 &6&83&8
\end{array}
\]
where a pair is again written as a string. In these four cases the
height forces each indicated label to be one.

Here is a common obstruction. The top layer for \(E_i\) is the
irreducible Levi module generated by the highest-root vector.
Indeed it is Levi-stable and killed by the positive radical, so every
Levi highest vector in it is highest for the ambient algebra.
The component of the deleted diagram carrying the nonzero highest
weight is \(A_s\), with that weight at an end. In the three rows
\(s=1,2,1\), respectively. Thus \(c_{\theta_i}(E_i)=s+1\).
Starting at \(\theta\), successively subtract the simple roots along
the path from the node with nonzero coroot pairing to \(i\), including \(i\).
These paths are \(1,2\) in \(E_7\) and \(7,6,5\) or \(7,6\) in \(E_8\).
At each step the pairing with the next coroot is positive, so all
the resulting vectors are roots. They still involve \(i\), and
no subtraction changes their \(f\)-degree. Together with \(\theta\)
this gives \(s+2\) roots of degree \(\theta_i\) already in the old
radical, contradicting the left inequality in~\eqref{eq:layers}.
This proves descent for the exceptional markings under consideration.
Type \(G_2\) has real rank at most two.

The proof of the exceptional comparisons uses only diagram deletion
and root strings. The accompanying script checks these comparisons
independently by enumerating roots. It also checks selected classical
cases and other finite identities.

\subsection{Abelian symplectic and spin radicals}\label{sec:spin}

For an abelian radical the square of the adjoint action of an
element of a conjugate ideal gives a direct test on the Levi
projection. We work over the complex numbers, taking the sum of
corresponding radicals in the two-factor case. In symplectic type
the last mark gives \(V=\operatorname{Sym}^2 A\) in
each factor, with Levi \(\mathfrak{gl}(A)\). A conjugate \(I\) of the sum is an abelian
ideal of the same dimension. For \(x\in I\), \((\operatorname{ad}x)^2\) vanishes on each
\(V\) because \([x,V]\subset I\). The Levi projection \(X\) is nilpotent and acts there by
the tensor action. A nonzero \(X\) has a vector \(a\) with \(X^2a=0\), \(Xa\ne0\), and the
square on \(a^2\) is \(2(Xa)^2\ne0\). Thus the projection is zero in every factor and
equality of dimensions gives the original radical.

For a spin mark in type \(D_l,\ l\ge5\), use \(V=\bigwedge^2 A\), \(\dim A=l\). The same
square test shows every projected \(X\) has rank at most one. A Jordan chain \(a\mapsto
b\mapsto c\mapsto0\) gives a nonzero square on \(a\wedge b\), and two chains of length two
also give a nonzero square. A linear space \(J\) of such rank-at-most-one maps has common
image line or common covector up to scalars. Indeed two independent left factors require
proportional right factors by addition, after which every other right factor is forced. All
these maps are nilpotent.

Let \(j=\dim J>0\). The intersection of \(I\) with the sum of the \(V\)'s lies in the sum of
the joint kernels of the projected actions. For a common image line the kernel in \(V\) has
dimension
\(l-1+\binom{l-1-j}{2}\), by splitting off that line and contracting the remaining bivectors
with the \(j\) covectors. Its codimension exceeds \(j\) by \(j(2l-5-j)/2>0\) for \(l\ge5\)
and \(j\le l-1\). For a common covector \(f\) and \(j\ge2\), the kernel is \(\bigwedge^2\ker
f\), of codimension \(l-1\ge j\). The one-dimensional case was covered by the common image
line. Summing the bounds, equality of dimensions forces equality in every factor,
independence of the projections, and the entire joint kernel in \(I\).

We justify that there is no graph ambiguity in this equality case. The original sum of spin
radicals is invariant under all derivations by the first part of Lemma~\ref{lem:grading}
(\(m=1,\ j_i=0\)), as is its conjugate. The original grading then splits \(I\) into its Levi
projection and its intersection with the original sum. In every changed factor it is
\[
 \bigwedge^2\ker f\ +\ \{a\otimes f:a\in\ker f\}.
\]
This is the radical for the other spin node, as seen by exchanging the last isotropic
coordinate with its dual in the orthogonal split model.

\paragraph{Triality.} For \(D_4\) the three end nodes are permuted by diagram automorphisms.
When two end nodes occur we may relabel them as the two spin
nodes. Their sum marks the isotropic 3-plane.
Lemma~\ref{lem:separate} applies to the pair. The total depth is
two, so the sum satisfies the strict hypothesis. We can therefore
test an individual end node. All height-one labels are individual
end nodes of radical dimension
six, so all right comparisons are equalities. If the contact node is present with just one
end node, relabel the latter as node 1 and use the height-two comparison at node 2. The same
choice works for types \(B\) and \(D\) with marks 1 and 2. The low-rank identifications
\(D_3=A_3,\ B_2=C_2\) are understood.

\section{Two rectangular ideals in type A}\label{sec:rectangles}

For a single interior mark in type A the radical is abelian and the
grading has depth one. Lemma~\ref{lem:grading} still gives invariance
under derivations, but its strict hypothesis for extending the
degree-zero part fails. We shall compare the radical \(V\) with a field
conjugate \(I\) by looking at their bracket. The two matrix algebras acting
on opposite inputs act by commuting operators on the output. The
divisibility this imposes on dimensions persists even when the two
simple factors are coupled in \(\mathfrak u\).

Suppose an interior cut in \(\mathfrak{sl}_m\) occurs among the
radicals in \(\mathfrak u\). With two simple factors we take the
same cut in corresponding coordinates, labelling the second diagram
by real conjugation. Dualizing if necessary puts the larger block
first, so \(m=k+t,\ k\ge t\ge2\). All vector spaces in this section
are complex. The radical is a sum of rectangles
\[
 V=\bigoplus_i V_i,\qquad V_i=\operatorname{Hom}(T_i,A_i),
              \quad \dim T_i=t,\quad \dim A_i=k .
\]
The index runs over the one or two factors. The parabolic preserves \(A_i\),
with quotient \(T_i\). We split the quotient using a Levi containing
the complexification of the reductive group acting
in~\eqref{eq:normalizer}. The connected group \(H\) preserves each
cut by the finiteness argument of \secref{conjugation}, and
\(V\subseteq\mathfrak u\).

We will show that if a conjugate \(I=\sigma V\) fails to be a
parabolic radical, then
\begin{equation}\label{eq:rectangle-bound}
\delta_{\rm abs}\ge m-2.
\end{equation}
For example, in \(\mathrm{SL}_6(\R)\) we have \(d=20\), \(r=5\).
At \(i=16\), \eqref{eq:normalizer} gives \(\delta\le3\), whereas
a nonparabolic conjugate of an interior rectangle would require
\(4\le\delta_{\rm abs}\le\delta\) by~\eqref{eq:rectangle-bound}
and the comparison with real rank below. For unitary real forms
we will also use a second cut supplied by the Hermitian structure.

\subsection{Intersections of abelian ideals}\label{sec:intersection}

The first part of Lemma~\ref{lem:grading} applies to \(V\), since its marks are interior,
\(m_{\rm grading}=1\), \(j_i=0\). Thus \(V,I\) are invariant under every derivation of
\(\mathfrak u\). In particular \(I\) is split by the original grading, so
\[
 D=I\cap V,\qquad I=D\oplus J
\]
where \(J\) is a subspace of the block diagonal Levi. Both ideals are self-centralizing in
\(\mathfrak u\), by the faithful action of the trace-constrained Levi on the rectangle and
transport by \(\sigma\).

The bracket also admits a second description. In the decomposition
\(I=\bigoplus_j \operatorname{Hom}(T'_j,A'_j)\) obtained by
transport via \(\sigma\), all dimensions are unchanged. The action of
\(\mathfrak h_{\rm act}\) preserves each summand and has the usual left and right matrix
form in both descriptions, by~\eqref{eq:rational-action}. We use primes for this second
description, with the roles of \(I,V\) exchanged. Explicitly, apply the original block model
to the pair \(V,\sigma^{-1}V\) and transport that entire description by \(\sigma\). The new
spaces can be read as coefficient spaces in transported bases. This gives a second block
model of the same abstract \(\mathfrak u\) without identifying the two ambient algebras. In
particular the bracket in the second model is still matrix multiplication for the
diagonal-block action on its rectangle. Write \(I_j=\operatorname{Hom}(T'_j,A'_j)\).

In a factor, write \((a,b_0)\) for the projection of an element of \(J\) to the diagonal
blocks. Both matrices are nilpotent. The square of \(X\mapsto aX-Xb_0\) on the rectangle is
zero, since \(I\) is an abelian ideal. If both matrices were nonzero, taking a two-step
Jordan string in the first space and in the dual of the second would give a nonzero mixed
term on the tensor product of the two starting vectors. Thus one block vanishes. A vector
space cannot be the union of two proper subspaces, so throughout a given factor the action
is confined to one side.

Call a factor active if the projection of \(J\) to it is nonzero.
For the moment we put the acting side first in each active factor,
dualizing and interchanging the dimensions if necessary. In this
convention \(A_i\) denotes the space on which the projection
acts and \(T_i\) the other space.

The maps on the acting space determine a flag. Let
\(K_i\subseteq A_i\) be their joint kernel and \(P_i\) the span
of their images. Since \([I,[I,V]]=0\), any two of the projected
maps have zero product. Thus \(P_i\subseteq K_i\). We keep track
of the quotient by the kernel, the image span and the space
between the two terms of the flag by writing
\[
  Q_i=A_i/K_i,\quad q_i=\dim Q_i,\quad p_i=\dim P_i,\quad
  a_i=\dim(K_i/P_i).
\]
In inactive factors take \(K_i=A_i,\ P_i=0\). Self-centralization gives \(D=C_V(I)\).
Evaluation of the bracket therefore gives
\begin{equation}\label{eq:joint-kernel}
D=\bigoplus_i K_i\otimes T_i^*,\quad
 R=[I,V]=\bigoplus_i P_i\otimes T_i^*,\quad
 J\subseteq\bigoplus_i\operatorname{Hom}(Q_i,P_i).
\end{equation}
These assertions hold even for linked projections, since one may use inputs from a single
\(V_i\) when computing the bracket. The same statements hold in the primed description,
using \(I/D\) in place of \(V/D\). The flags \(P_i\subseteq K_i\subseteq A_i\) are invariant
under the diagonal-block action of \(\mathfrak h\). For instance \(D,R\) are invariant and
their displayed tensor forms recover these spaces. The same is true of the primed flags.

We can now see the two matrix actions on the same space. The
bracket descends to a bilinear map
\[
           (I/D)\times(V/D)\longrightarrow R.
\]
Its values span \(R\) and it has zero kernel in each input. The product of full endomorphism
algebras of \(T_i^*\) for active \(i\) acts on the second input and on \(R\), compatibly
with the bracket. The primed product acts in the same way on the first input and on \(R\).
Denoting the bracket here by \(b\), we have, for an operator
\(a\) in the unprimed product and \(c\) in the primed product,
\[
           ac\,b(x,y)=b(cx,ay)=ca\,b(x,y).
\]
Since the bracket values span \(R\), the two actions on \(R\) commute.

Consequently \(P_i\) is a module for the primed product. This follows also by taking the
commutant of the unprimed matrix units on \(R\). Every simple module for the primed product
has dimension at least \(t\), by the matrix units. Thus \(p_i\ge t\) in an active factor.
Since \(p_i<\dim A_i\), the acting side must always be the larger side, in both
descriptions. Equal sides preclude any active factor. We now return to the original
dimensions. Inactive factors have \(q_i=0\).

In particular
\begin{equation}\label{eq:multiplicities}
P_i=\bigoplus_j T_j'^*\otimes H_{ij},\quad
 p_i=t h_i,\qquad h_i=\sum_j\dim H_{ij},\qquad
 \dim J=t\sum_i q_i.
\end{equation}
The dimension equality follows from \(\dim J=\dim(I/D)=\dim(V/D)\) and \(V/D=\bigoplus_i
Q_i\otimes T_i^*\). The nonzero pairs \((i,j)\) correspond to nonzero intersections of the
images of the two central idempotents on \(R\). Interchanging descriptions gives the same
multiplicities, since the joint block there has dimension \(t^2\dim H_{ij}\).

\subsection{Counting missing directions}\label{sec:dimensions}

There are two ways for the algebra \(\mathfrak m\) of \secref{weights}
to fall short of a full triangular algebra. Its action on the
successive quotients of the flags may be smaller than the full
triangular action there, and some maps between the quotients may
be missing. Separating these contributions avoids counting a
relation between factors twice.

The flags in~\eqref{eq:joint-kernel} admit splittings stable under
the reductive Levi of \(H\). In each factor we use triangular
bases in the four successive blocks
\[
                  P_i,\quad K_i/P_i,\quad Q_i,\quad T_i.
\]
The bases can be \(B\)-weight bases. Indeed \(\mathfrak m\subseteq\mathfrak h\), since
\(U\le H\). In particular the algebra \(\mathfrak m\) preserves these flags and is
normalized by \(B\), so one may triangularize their solvable extension and split the
resulting flag under the torus. We omit zero blocks in inactive
factors and write \(\binom
x2=x(x-1)/2\). The codimension of \(\mathfrak m\) in the sum of
the full strictly triangular algebras is \(\delta_{\rm abs}\).
Let \(\mathcal D\) denote the strictly triangular spaces within
blocks, \(\mathcal O\) the blocks strictly above the block diagonal,
and \(\rho\) the projection to \(\mathcal D\). Computing with the
image and kernel of this projection gives
\[
  \delta_{\rm abs}=
     \operatorname{codim}_{\mathcal D}\rho(\mathfrak m)
      +\operatorname{codim}_{\mathcal O}(\mathfrak m\cap\mathcal O).
\]
For any test subspace \(L\subseteq\mathcal O\) the second term
is at least \(\dim L-\dim(L\cap\mathfrak m)\), even when entries
in different blocks are linked.

We first test the off-diagonal term on maps into the joint kernel.
Any element of \(\mathfrak m\) acting trivially on all four
associated blocks in every factor lies in \(\mathfrak u\). Indeed the image of \(\mathfrak
s\) on all the blocks is faithful at Lie algebra level since the kernel is strictly
triangular. Its intersection with the image of \(\mathfrak u\) is a nilpotent ideal of a
semisimple algebra and is zero. In particular the intersection of \(\mathfrak m\) with the
pure maps \(\bigoplus_i\operatorname{Hom}(Q_i,K_i)\) is exactly \(J\).
Indeed, every pure map in this intersection commutes with \(D\)
and \(J\), hence belongs to \(I\) by self-centralization. Since it is
block diagonal for the original cut, it belongs to \(J\), the
intersection of \(I\) with the chosen Levi algebra. Conversely,
every element of \(J\) is a pure map of this form in \(\mathfrak m\).
This gives an off-diagonal loss of at least
\begin{equation}\label{eq:off-diagonal}
\sum_{i\ {\rm active}} q_i(p_i+a_i-t).
\end{equation}

\paragraph{Multiplicity at least two.} The action on each \(P_i\) normalizes the primed
matrix algebra under commutators in~\eqref{eq:multiplicities}. Indeed every element of
\(\mathfrak m\) acts through \(\mathfrak h_{\rm act}\). On \(R\) its commutator with a
primed matrix is again a primed matrix, by the primed tensor action
and~\eqref{eq:rational-action}. Restricting to the unprimed
summand and using~\eqref{eq:joint-kernel}, we see that the action
on \(P_i\) preserves the isotypic blocks and is a sum of actions
on the two tensor factors in each block. Indeed, a derivation of a
product of full matrix algebras kills the central idempotents and
is inner on each matrix algebra. Subtracting an implementing matrix
leaves an element of the commutant. The nilpotent image on \(P_i\)
therefore has dimension at most
\[
                    h_i\binom t2+\binom{h_i}2 .
\]
In fact, the two matrices on each tensor block can be made
nilpotent by opposite scalar shifts, since all sums of their
eigenvalues vanish. Equivalently, we take their traceless
representatives. Triangularizing the projected nilpotent Lie
algebras and summing over the blocks gives the estimate. Thus if
\(h_i=h\ge2\) in any active factor, the additional diagonal loss
is at least \(\binom h2(t^2-1)\). Combining with~\eqref{eq:off-diagonal} gives
\begin{equation}\label{eq:multiplicity-bound}
\delta_{\rm abs}\ge q_i((h-1)t+a_i)+\binom h2(t^2-1)
             \ \ge\ q_i+a_i+ht+t-2=m-2.
\end{equation}
For the second inequality the difference is nondecreasing in \(q_i\) and \(a_i\). At
\(q_i=1,\ a_i=0\) it is \(\binom h2(t^2-1)-2t+1\ge0\). This
proves~\eqref{eq:rectangle-bound} in this case. The same count applies to a primed
multiplicity of at least two. More explicitly, apply the count in the original ambient group
to \(\sigma^{-1}V\) in place of \(I\). Applying \(\sigma^{-1}\) to the primed description of
the pair recovers exactly those data. This step uses no extension of \(\sigma\) to the
ambient group.

\paragraph{Multiplicity one.} It remains to consider \(h_i=h'_j=1\) in every active factor.
By the joint idempotents these factors are matched in pairs. The dimension equality
in~\eqref{eq:multiplicities} gives
\begin{equation}\label{eq:full-maps}
J=\bigoplus_{i\ {\rm active}}\operatorname{Hom}(Q_i,P_i).
\end{equation}
The summand of \(I/D=J\) supported at \(i\) is supported at its matched \(j\) in the primed
description. Indeed the bracket of this input with all second inputs lies in the single
joint output block, and the bracket has zero input kernels. The converse follows from the
same argument with primes reversed. Equivalently, the preimage
of a single output block under bracketing with \emph{all} second
inputs picks out exactly the corresponding first-input summand.
Comparing the dimensions of these input summands gives
\(q_i=q'_j\) and \(a_i=a'_j\).

If all active \(a_i=0\), the result is already a sum of full radicals. In each changed
factor~\eqref{eq:joint-kernel} and~\eqref{eq:full-maps} give all maps from \(Q_i\oplus T_i\)
into \(P_i=K_i\). In every unchanged factor we retain the original rectangle.

It remains to account for a nonzero intermediate space. Suppose
\(a=a_i>0\) in a matched pair \(i,j\), and put \(q=q_i\). This pair
already contributes \(qa\) to~\eqref{eq:off-diagonal}. We can
increase this lower bound on the off-diagonal codimension by \(t\)
and obtain a separate diagonal codimension of at least \(\binom t2\).

First let \(x\in\mathfrak m\) have diagonal projection supported
only on \(P_i\). In unprimed coordinates
\[
              D/R=\bigoplus_s (K_s/P_s)\otimes T_s^* ,
\]
so \(x\) acts trivially there. Off-diagonal blocks acting on \(K_s\)
send it into \(P_s\), and the rectangular part commutes with \(D\).
In primed coordinates the summand
\((K'_j/P'_j)\otimes T_j'^*\) has first dimension \(a>0\).
A tensor sum acting as zero on a product of nonzero spaces has
scalar parts, as one sees by commuting it with matrix units.
Thus the \(T_j'^*\)-part of \(x\) is scalar. On \(R\) the action
commutes with the primed endomorphisms on the matched block.
On \(P_i\) it is therefore scalar, hence zero by nilpotence.
Thus the diagonal image meets the strictly triangular subspace
supported on \(P_i\) only at zero, giving codimension at least
\(\binom t2\).

Now enlarge the test space \(\bigoplus_s\operatorname{Hom}(Q_s,K_s)\)
by the \(t\)-dimensional space of maps
\(X=p\otimes f:K_i/P_i\to P_i\), for a fixed nonzero covector \(f\)
and variable \(p\in P_i\). Any element \(x\) of its intersection
with \(\mathfrak m\) lies in \(\mathfrak u\) and has zero diagonal
projection. The preceding scalar argument applies again. Thus on
\(D'_j=K'_j\otimes T_j'^*\) its action commutes with the full
endomorphism algebra of \(T_j'^*\). By multiplication in the original
blocks, \(xD\) lies in the single matched block of \(R\) and equals
\(\operatorname{im}X\otimes T_i^*\). The action preserves the
individual primed summands, so this is also the image of \(D'_j\).
It is invariant under the primed matrix algebra. Since \(P_i\) is
a simple module of dimension \(t\ge2\), the image of \(X\) cannot
be a line. Thus \(X=0\). Enlarging the test space by \(t\)
dimensions leaves its intersection with \(\mathfrak m\) unchanged.
The same argument works for every choice of \(f\).
Combining the losses gives
\[
  \delta_{\rm abs}\ge qa+t+\binom t2\ge q+a+2t-2=m-2 ,
\]
since the difference in the second inequality is
\((q-1)(a-1)+\binom{t-1}2\). This completes~\eqref{eq:rectangle-bound}.

\subsection{Returning to real rank}\label{sec:real-forms}

We have \(\delta_{\rm abs}\le\delta+N_{\mathfrak g}-n\) because the positive complex root
count of \(\mathfrak s\) is at least \(n_S^+\). Here \(\delta\le r-2\). For the split form
\(N_{\mathfrak g}=n,\ r=m-1\). For the complex group regarded as real, \(N_{\mathfrak g}=n,\ r=m-1\)
again, counting both complex factors. For \(\mathfrak{su}^*(m)\) with \(m=2l\),
\(N_{\mathfrak g}-n=l,\ r=l-1\), by the quaternionic triangular model with four real
dimensions per strict entry. In all three cases \(\delta_{\rm abs}\le m-3\). Thus every
conjugate is a full radical, as desired.

For \(\mathfrak{su}(p_0,q_0)\) the possibly large compact middle block is harmless for a
different reason. If \(k=t\) no active factor was possible. Otherwise complex conjugation
for the real form takes the radical of the \(k\)-plane to the radical of its Hermitian
orthogonal \(t\)-plane \(L\). Both are in \(\mathfrak u\) and the flags are nested, so
\(L\subset A\). In particular \(\mathfrak u\) contains every map \(A/L\to L\), extended by
zero on \(T\).

If a conjugate is changed, the space \(P\) from~\eqref{eq:joint-kernel} is invariant under
these maps and has dimension at least \(t\). It must contain \(L\), since either it is
contained in \(L\) and has equal dimension, or the maps take one of its vectors onto all of
\(L\).

If \(\dim P>t\), the action on \(P\) contains rank-one nilpotent maps from \(P/L\) into
\(L\). This is impossible in the tensor action of \secref{dimensions} on \(P=T'^*\otimes
H_{11}\) with both dimensions at least two. A nonzero nilpotent tensor sum has rank at least
two. If one traceless part vanishes, use repetition. If both are nonzero, take the bottom
two vectors in one Jordan string of each nilpotent traceless part. On their tensor product
the sum has rank two. Thus \(P=L\). With one factor the matched multiplicities agree. If
\(a>0\), every pure map \(K/P\to P\) is present, contradicting the
one-column argument above. Therefore \(a=0,\ h=1\) and the conjugate is a full radical. This proves
the assertion for every real form of type A with an interior cut.

\section{The remaining radicals}\label{sec:remaining}

For an interior cut in type A, the two actions on the bracket
settled the question of descent. The end nodes are still to be
considered, together with a few markings in other types. If there
is one mark per factor and the real Levi has simple derived algebra,
the normalizer estimate forces the Levi projection of the lattice
span to vanish. In the remaining Heisenberg cases we prove rationality
using the action on \(\mathfrak u\) of a simple Levi factor in
orthogonal type or of a split central element of the Levi in type \(A\).

\begin{proof}[Completion of the proof of Lemma~\ref{lem:descent}]
Recall the maximal sum \(\mathfrak v_*\) of \secref{conjugation}.
If \(\mathfrak w_*=0\), then \(\mathfrak v_*=\mathfrak u\) is
already rational. We may therefore assume the projection to the
Levi is nonzero. The remaining possibilities are as follows, in
the absolute diagram of each factor when there are two.

\begin{itemize}
\item In type \(A\) only the two end nodes remain, singly or together. In type \(C\) only
the first remains, by \S\S\ref{sec:roots}--\ref{sec:spin}.
\item In types \(B\) and \(D\) only nodes 1 and 2 can remain after the height-two and spin
arguments, up to triality in \(D_4\). If they occur together, apply \secref{roots} at node 2
with the pair as \(D\). The total grading has depth three. For a single \(D_4\) end node use
the argument for a simple derived Levi below.
\item In the exceptional diagrams of \secref{roots} the only possible remaining set is a
singleton. These nodes are either cominuscule (highest coefficient one) or the contact mark
with \(m=2,j_i=1\), by Table~\ref{tab:exceptional}. Rank two was
treated at the start of \secref{gradings}.
\end{itemize}

\par\smallskip\noindent\emph{A simple derived Levi.} With a single mark per factor, the real
split center of \(L_*\) has dimension one. Indeed the Lie algebra of the complex Levi center
has one coordinate or a conjugate pair of coordinates, and a real proper parabolic has a
nonzero split grading. On this split line the trace on \(\mathfrak u\) is nonzero away from
zero, by the positive radical weights and zero action on \(\mathfrak w_*\). Since \(Z\) is
split and \(\mathfrak h\) has zero trace on \(\mathfrak u\), \(Z\) cannot be central in
\(\mathfrak l_*\). Lemma~\ref{lem:alternative} supplies a simple factor in \(\mathfrak s\)
with zero projection of \(\mathfrak w_*\). If the derived real Levi is simple this is
impossible since \(\mathfrak w_*\ne0\) is unipotent and hence projects trivially to the
central torus. A toral Levi would already give \(\mathfrak w_*=0\). This covers all the
remaining singletons with connected deleted diagram, including the lone end marks of A. A
conjugate pair of identical connected diagrams exchanged by real conjugation gives one real
simple algebra here.

\par\smallskip\noindent\emph{Heisenberg radicals.} The only remaining single marks with
disconnected deleted diagrams are the contact marks of orthogonal type. Together with the
two ends of type \(A\) they can be treated by the following argument. In each complex factor
the radical is Heisenberg, with first layer \(E_0\) and one-dimensional center \(\mathfrak
z_0\), of degree two. In orthogonal type this is the isotropic 2-plane model of
\secref{roots}, with the exterior product on the two-space giving a nondegenerate
alternating form after tensoring with the orthogonal form. For the two ends of A the blocks
have sizes \(1,m-2,1\) and the bracket pairs a row and a column. Write \(E_0,\mathfrak z_0\)
also for the direct sums when there are two factors. Then \(Z(\mathfrak u)=\mathfrak z_0\),
by the centralizer argument of \secref{extension} and the zero action of the nilpotent
projection on each central line.

In the orthogonal case take for \(\mathfrak k\) the complexification of the factor found in
Lemma~\ref{lem:alternative}. It centralizes \(\mathfrak w_*\), kills the centers, and
satisfies \([\mathfrak k,\mathfrak u]=E_0\). Indeed in each factor the first layer is an
irreducible Levi representation and each simple Levi ideal acts nontrivially, by
faithfulness and generation.

For type \(A\) with both ends, the derived Levi is simple when nonzero, so \(Z\) must be
central in \(\mathfrak l_*\) since \(\mathfrak w_*\ne0\). In
this case we take \(\mathfrak k=\mathbb C Z\).
If the two first-layer scalar weights in a factor are \(x,y\), the center has weight
\(x+y\). In the absolutely simple case the action on the real central line has trace zero by
lattice preservation. In general the center of \(\mathfrak u\) is rational, so the identity
component of the algebraic closure of the acting lattice normalizer has determinant one
there. With two copies the real split element has equal real values on the conjugate lines,
so again \(x+y=0\). The weights cannot both be zero by faithfulness and real conjugation.
This gives the same three properties.

It is these properties of the action that we can transport by a
field automorphism. Viewed in \(\mathfrak h_{\rm act}\), the algebra
\(\mathfrak k\) has conjugate \(\mathfrak k'\) in the same algebra
by~\eqref{eq:rational-action}. The conjugate acts completely
reducibly on \(\mathfrak u\) and kills \(\mathfrak z_0\).
Complete reducibility follows from semisimplicity of the Lie
algebra or from diagonalizability in the one-dimensional case.
For \(W'=[\mathfrak
k',\mathfrak u]\) we therefore have
\begin{equation}\label{eq:heisenberg}
[W',W']=\mathfrak z_0,\qquad
           \sigma\mathfrak v_*=W'+\mathfrak z_0.
\end{equation}
To prove \(W'\subseteq\mathfrak v_*\) we use the bracket on
\(E=\mathfrak v_*/\mathfrak z_0\). Choosing a coordinate on each
central line and summing the alternating bracket forms gives a
symplectic form. Both \(\mathfrak k'\) and the action of
\(\mathfrak u\) preserve it. In the decomposition
\(E=E^{\mathfrak k'}\oplus M\) with \(M=\mathfrak k'E\), invariance
and complete reducibility make the summands orthogonal and
nondegenerate.

Each vector of \(M\) lifts into \([\mathfrak k',\mathfrak v_*]\subset W'\). Thus
by~\eqref{eq:heisenberg} the action of every \(x\in W'\) on \(E\) kills \(M\). Its image is
in \(E^{\mathfrak k'}\) by symplectic skew-adjointness, so it commutes with \(\mathfrak
k'\). The action map \(\mathfrak u\to\operatorname{End}(E)\) is \(\mathfrak
k'\)-equivariant. Since \(W'=\mathfrak k'W'\), its image on \(W'\) must vanish. The kernel
is precisely \(\mathfrak v_*\) by faithfulness of the Levi on degree one. This proves the
claim. Dimension in~\eqref{eq:heisenberg} now gives \(\sigma\mathfrak v_*=\mathfrak v_*\).

The rationality criterion of \secref{conjugation} now applies in the last remaining case.
\end{proof}

\section{Proofs of the homological bounds}\label{sec:conclusion}

We return to the filtration by unipotent groups. In rank at least
two, the relative estimate and the descent lemma force each vertex
contributing above the threshold to contain a full radical latticed
by intersection. In those degrees we can therefore discard vertices
containing no such radical and retract the remaining poset onto the
radicals themselves.

We work first in the adjoint group. Let \(\mathcal P(\Gamma)\) be
the subposet of \(\mathcal U(\Gamma)\) consisting of full unipotent
radicals of proper real parabolics. The comparison requires no
volume hypothesis.

\begin{proposition}\label{prop:fullposet}
For every torsion-free discrete \(\Gamma\) and \(r\ge2\), inclusion induces
an isomorphism for all \(i>n\) and all \(M\),
\[
  H_i^\Gamma(\mathcal P(\Gamma);M)
      \longrightarrow H_i^\Gamma(\mathcal U(\Gamma);M).
\]
\end{proposition}
\begin{proof}
Let \(\mathcal A\) be the upward closure of \(\mathcal P(\Gamma)\)
in \(\mathcal U(\Gamma)\). Passing to this larger poset has the
advantage that every vertex outside it retains its full upper link
when we add the remaining vertices in descending dimension.

For \(U\in\mathcal A\) consider the sum of the Lie algebras of all
members of \(\mathcal P(\Gamma)\) contained in \(U\).
By \secref{conjugation} there are only finitely many and the sum is a
parabolic radical. Each summand is rational for \(\Gamma\cap U\),
so the sum is rational too. Exponentiation gives an equivariant
order-preserving retraction to \(\mathcal P(\Gamma)\) lying below
the identity. It is an equivariant homotopy equivalence.

We now add the vertices outside \(\mathcal A\) in the order just
described. Each new \(U\) has its full upper link, and no vertex
of \(\mathcal A\) lies below \(U\). Its relative term
is therefore still~\eqref{eq:link}. If this term is nonzero in a
degree \(i>n\), Lemma~\ref{lem:rel} with \(D=D_1=\Gamma\) gives,
for \(\Delta=N_\Gamma(U)\),
\[
  1\ne U=\operatorname{span}_{\rm lat}(\Delta\cap R_H),
             \qquad \hd D_0+s(S)\ge i .
\]
Here the equality follows from the upper-link contraction, and the
inequality is~\eqref{eq:kernelbound}. Proposition~\ref{prop:span},
Lemma~\ref{lem:loss} and Lemma~\ref{lem:descent} now give a full
radical in \(U\) rational for \(\Delta\cap U=\Gamma\cap U\).
Malcev's theorem puts \(U\) in \(\mathcal A\), a contradiction.
Thus the relative groups vanish in degrees \(i\) and \(i+1\).
The finite filtration gives the isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
At infinite covolume, Theorem~\ref{thm:C} and Proposition~\ref{prop:mixed}
make~\eqref{eq:unipotent-image} surjective for \(i>n\).
By Proposition~\ref{prop:fullposet} the same holds with
\(\mathcal P(\Gamma)\) as source poset. Nonvanishing forces this
poset to be nonempty. Any member \(V\) gives the required lattice.

To return to the original group, let \(f:G\to G_{\rm ad}\) be the
central covering onto the connected adjoint group. The connected
lift \(\widetilde V\) maps isomorphically to \(V\) because \(V\)
is simply connected. It has finite index in \(f^{-1}(V)\).
Consequently \(\Gamma\cap\widetilde V\) projects to a finite-index
subgroup of \(f(\Gamma)\cap V\), and is uniform in \(\widetilde V\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The case \(r=1\) follows from the duality argument in \secref{conventions}. If \(r\ge2\)
and the bound fails, Theorem~\ref{thm:B} gives a horospherical lattice
in the adjoint image \(f(\Gamma)\). Write \(\mathbf G\) for the real
algebraic adjoint group, so that \(G_{\rm ad}=\mathbf G(\R)^0\) has
finite index in \(\mathbf G(\R)\). The Lie algebra is simple over
\(\R\), so the horospherical lattice is indecomposable in the sense
of Benoist and Miquel. Apply their arithmeticity theorem
\cite[Definition~2.14 and Theorem~2.16 in the preprint]{BM}
to the discrete Zariski-dense subgroup \(f(\Gamma)\) of the full group
\(\mathbf G(\R)\) of real points. It has finite covolume there, hence
also in \(G_{\rm ad}\). The finite covering \(f\) then gives finite
covolume in \(G\), a contradiction.
\end{proof}

\subsection{From one horospherical lattice to a normal one}

In the case \(H_{d-1}(Y;\R)\ne0\), the proof of
\cite[Proposition~7]{WP} intersects a horospherical lattice with
the unipotent radical of the algebraic closure and uses the dimension
hypothesis to obtain a uniform lattice in the kernel of a parabolic
modular character. We start with the same intersection. To dispense
with the homological hypothesis, we recover the missing root spaces
by taking translates.

\begin{lemma}\label{lem:normal}
In the adjoint group, let \(\Gamma\) be torsion-free, discrete and
not Zariski dense. If \(\mathcal P(\Gamma)\ne\varnothing\), there
is a largest member of \(\mathcal P(\Gamma)\) normalized by \(\Gamma\).
\end{lemma}
\begin{proof}
Let \(H\) be the algebraic identity component of the closure of
\(\Gamma\), and choose \(V_0=R_u(Q)\in\mathcal P(\Gamma)\).
Lattice density and connectedness give \(V_0\subset H\).

We use the fact that a reductive algebraic subgroup containing a
full nonzero parabolic radical of a simple group has the whole Lie
algebra. Indeed if \(H\) were reductive, the Killing form of
\(\mathfrak g\) would restrict nondegenerately to \(\mathfrak h\).
On the complexification this is the trace form of a faithful Lie
algebra action, negative definite on a compact real form by
averaging a Hermitian metric over a compact form of the subgroup.
Now \(\mathfrak h^\perp\subseteq\mathfrak v_0^\perp=\mathfrak q\), so
\[
  [\mathfrak v_0,\mathfrak h^\perp]\subseteq
  \mathfrak v_0\cap\mathfrak h^\perp=0 .
\]
The centralizer of \(\mathfrak v_0\) is its center, as in
\secref{extension}. Thus \(\mathfrak h^\perp=0\), proving the fact
and contradicting properness here.

Since \(R_H\ne1\), Borel--Tits gives a proper real parabolic
\(P_0\) containing \(N_G(R_H)\), hence containing \(\Gamma\) and
\(H\), with \(R_H\subseteq N=R_u(P_0)\). Then \(H\cap N=R_H\),
since the intersection is normal and unipotent. In particular
\(V_0\cap N=V_0\cap R_H\) is latticed. To see this, use the
projection of \(H\) to its adjoint semisimple quotient from
Lemma~\ref{lem:rel}, now for \(\Delta=\Gamma\).
The unipotent group \(V_0\) lies in \(H(\R)^0\), and its lattice
projects discretely by the discreteness argument there. The kernel
on \(V_0\) is \(V_0\cap R_H\), so the fiber over the identity coset
in the projected quotient is compact.

The intersection is latticed, but it need not yet contain all the
root spaces of a parabolic radical. We can enlarge it without losing
rationality by taking the span of its translates. Let \(U\) be the
lattice span of \(\Gamma\cap R_H\). The subspace
\[
 \mathfrak a_0=
 \sum_{\gamma\in\Gamma\cap H(\R)^0}
       \operatorname{Ad}(\gamma)(\mathfrak v_0\cap\mathfrak n)
       \ \subseteq\mathfrak u
\]
is rational for \(\Gamma\cap U\) by the preceding paragraph, and
\(H\)-invariant by density. We prove that it is a full radical.

To identify its roots we work over \(\mathbb C\). Since \(\mathfrak v_0\subseteq\mathfrak p_0\),
orthogonality gives \(\mathfrak n\subseteq\mathfrak q\).
Thus \(\mathfrak n+\mathfrak v_0\) is unipotent, and a Borel
whose nilradical contains the sum lies in both parabolics.
Let \(I,J\) mark \(P_0,Q\) in this diagram. In each simple factor
both sets are nonempty, since any two factors are exchanged by
real conjugation. Conjugation by \(N\) puts a Levi of \(H\) in
the standard Levi of \(P_0\). This change of coordinates preserves
both radicals and transports their \(H\)-span.

Call a component \(C\) of the diagram off \(I\) active if it meets
\(J\). The projected \(H\) in the Levi of \(P_0\) is reductive
because \(H\cap N=R_H\). Its intersection with the simple factor
for \(C\) contains the radical marked by \(J\cap C\). Indeed each
positive root subgroup supported in \(C\) and meeting \(J\) lies
in \(V_0\) and projects into this factor alone.
The identity component of that intersection is reductive,
being normal in the projected group. For active \(C\) the fact
proved above therefore puts the entire simple Lie algebra for \(C\)
in the chosen Levi of \(H\).

We can now read off the radical from the diagram. Its marks are
the nodes of \(I\) that belong to \(J\) or are adjacent to an
active component. This set is nonempty in each factor.
Every root in \(\mathfrak n\cap\mathfrak v_0\) involves one of
these nodes, by connectedness of its support. Their radical is
\(P_0\)-invariant, so it contains \(\mathfrak a_0\).
Conversely, consider a positive root involving one of these nodes
but missing \(J\). Follow a path from this node through an adjacent
active component to a node of \(J\). After the last vertex of the
path in the support, add the successive simple roots along the
remaining path. Each addition gives a root, by negative pairing
with the new coroot. The resulting root is in both radicals.
Bracketing back along the path with negative simple root vectors
of the active factor recovers the initial root space in
\(\mathfrak a_0\). This proves equality. The description is
unchanged on undoing the coordinate change since the radical is
\(P_0\)-invariant.

Thus \(\mathfrak a_0\) gives a nonzero real parabolic radical in
\(U\), latticed by rationality. The retraction of
Proposition~\ref{prop:fullposet} gives the largest latticed
radical \(V\) in \(U\).
Equivariance gives \(\Gamma\le N_G(V)\). Conversely, any latticed
radical normalized by \(\Gamma\) is contained in \(H\) by lattice
density and is normal there by Zariski closure. Hence it lies
in \(R_H\), and its lattice puts it in \(U\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
For the moment we identify \(\Gamma\) with its adjoint image.
Since the group has infinite covolume and contains a horospherical
lattice, Benoist--Miquel rules out Zariski density.
Lemma~\ref{lem:normal} now supplies the largest normalized radical
\(V\). The dimension calculation works for any normalized latticed
radical.

Let \(L=\Gamma\cap V\) and \(v=\dim V\). The image
\(\overline\Gamma\) in \(P/V\) is discrete. Indeed, given a sequence
of projected elements tending to the identity, a local section
gives lifts tending to the identity. The original elements differ
from these lifts by right factors in \(V\), which we may reduce
modulo \(L\) on the right into a compact set. The resulting elements
of \(\Gamma\) lie in a compact set, so only finitely many projected
values occur.

For a finitely generated torsion-free \(E\le\overline\Gamma\)
let \(\Gamma_E\) be its inverse image in \(\Gamma\).
Write \(e=\hd E\), finite by the action on the contractible
homogeneous space of the reductive quotient modulo a maximal compact.
The extension spectral sequence gives \(\hd\Gamma_E\le v+e\).
For equality, choose an \(E\)-module \(A\) with \(H_e(E;A)\ne0\).
The compact nilmanifold \(L\backslash V\) is orientable and
aspherical. Its top homology is a rank-one module \(\Z_\omega\)
for the action of \(E\) by conjugation, with character
\(\omega:E\to\{1,-1\}\). Inflate \(A\otimes_\Z\Z_\omega\) to
\(\Gamma_E\). By top-dimensional duality the \(v\)-th homology of
\(L\) with these coefficients is \(A\) as an \(E\)-module, the two
orientation signs cancelling. Thus the term \(H_e(E;A)\) in
bidegree \((e,v)\) survives, since no differential can enter from
a higher column or leave for a higher row. This proves equality,
and Shapiro's lemma gives the lower bound in~\eqref{eq:levi-formula}.

For the reverse inequality we must allow torsion in the projection.
We exhaust \(\overline\Gamma\) by finitely generated subgroups.
Each has a torsion-free subgroup \(E\) of finite index by Selberg's
lemma in the linear Levi quotient. The bound for \(\Gamma_E\) passes
to the full inverse image by \secref{conventions}, and then to
\(\Gamma\) by filtered direct limits of bar chains.

Finally, the connected lift of \(V\) to the original group is
normalized by \(\Gamma\) by uniqueness.
Latticed intersections correspond in both directions by the
finite-index argument in Theorem~\ref{thm:B}. Formula~\eqref{eq:levi-formula}
uses the adjoint projection throughout, so no linearity of a
finite cover is required.
\end{proof}

The existence of a largest normalized radical also determines the
equivariant homology of the poset whenever it is nonempty.

\begin{proposition}\label{prop:model}
Under the group and volume hypotheses of Theorem~\ref{thm:B},
form \(\mathcal P(\Gamma)\) in the adjoint group.
For every \(M\), projection induces an isomorphism
\[
           H_i^\Gamma(\mathcal P(\Gamma);M)
                \longrightarrow H_i(\Gamma;M)\qquad(i>n).
\]
If \(\mathcal P(\Gamma)\ne\varnothing\), it is an isomorphism in every degree.
\end{proposition}
\begin{proof}
If the poset is empty, both groups vanish in the indicated range
by Theorem~\ref{thm:B} and the empty-space convention. Otherwise
let \(V\) be as in Theorem~\ref{thm:F}. For each member \(W\),
the product \(WV\) is unipotent because \(W\) normalizes \(V\),
by density of \(\Gamma\cap W\). It is latticed by the subgroup
generated by the two lattices, and is a full radical by the common
Borel argument of \secref{conjugation}. Hence \(W\le WV\ge V\)
contracts the poset equivariantly, proving the assertion.
\end{proof}

\section{Lattices in maximal unipotent subgroups}\label{sec:split}

We turn to the maximum in Theorem~\ref{thm:G}. Suppose first that
the group normalizes the given maximal unipotent subgroup. The
lattice in that subgroup accounts for the maximal unipotent
dimension. How many split directions can the Levi projection
contribute? Preservation of the lattice gives a determinant
condition on every invariant rational subspace of the
abelianization. The point is to find enough such subspaces.
We shall see later how to use the same conditions when the group
normalizes only a smaller radical.

Fix a minimal parabolic \(P=N_G(N)=NAM\), where \(A\) is the
connected split torus in an Iwasawa decomposition and
\(M=Z_K(A)\) is compact. In this section alone \(M\) denotes the
compact factor. In the absolute Dynkin diagram of
\(\mathfrak g_{\mathbb C}\) let \(D\) be the set of nodes marking
\(P_{\mathbb C}\). These are the white nodes of the Satake
diagram. The restrictions \(\beta_i=\alpha_i|_{\mathfrak a}\)
for \(i\in D\) are the simple restricted roots, with repetitions
given by the arrows of the Satake diagram. We use additive root
notation on \(\mathfrak a\). For a complex group viewed as real,
there are two copies of the diagram and all nodes are white.

Let \(\mathcal O\) be the set of orbits on \(D\) under all
automorphisms of the absolute diagram preserving \(D\), and put
\(o=|\mathcal O|\). Thus we keep the colors and forget the Satake
arrows when taking automorphisms. The distinction matters, for
example, in type \(D_4\). For \(i\in D\) let \(W_i\) be the sum of
the root spaces in degree one with coefficient one at \(i\), and
put \(m_i=\dim_{\mathbb C} W_i\). Define
\[
 \mathfrak a_*=\bigcap_{O\in\mathcal O}
       \ker\left(\sum_{i\in O}m_i\beta_i\right),
 \qquad A_*=\exp\mathfrak a_*,\qquad P_*=NA_*M .
\]
The equations are independent. Indeed the Satake involution
preserves the marked set and the Cartan matrix. Paired nodes
therefore belong to the same orbit, and the sums have disjoint
nonempty supports in the restricted simple roots. In particular \(\dim A_*=r-o\).

\subsection{The determinant restrictions}

Suppose \(L=\Gamma\cap N\) is a uniform lattice and \(\Gamma\le P\).
To prove \(\Gamma\le P_*\) we must account for each orbit equation
using the rational structure supplied by the lattice. The associated graded algebra of
\(\mathfrak n\) for the lower central series is rational for \(L\).
It identifies with the grading by restricted height. Indeed the
white nodes have restricted height one, the black nodes have height
zero, and the complex radical is generated in degree one.
The projected lattices on the successive quotients are preserved
by \(\Gamma\), by rationality of the lower central series.
An element \(u\exp(H)m\in\Gamma\), with \(u\in N\), \(H\in\mathfrak a\)
and \(m\in M\), acts on this graded algebra by \(\exp(H)m\).

First let \(r\ge3\). On the complex graded algebra, the algebra of
degree-zero derivations is the full Levi algebra \(\mathfrak l\)
by Lemma~\ref{lem:grading} applied with \(\mathfrak u=\mathfrak v
=\mathfrak n_{\mathbb C}\). Indeed in each factor at least three
nodes are marked. In simply laced type the depth is at least three
and \(j_i\le1\). In non-simply laced type of rank at least three at
most one highest-root coefficient is one, so the depth is at least
five and \(j_i\le2\).

The graded algebra thus determines the marked diagram. Indeed, for
a Cartan of \(\mathfrak l\) and a choice of positive Levi roots,
the Levi roots together with the weights on the radical and their
negatives form the entire ambient root system. The positive roots
are the positive Levi roots and all the radical weights. This
recovers the simple roots and the subset \(D\). For any field
automorphism over \(\Q\) acting in the graded rational structure,
conjugation preserves the degree-zero derivations. Compose with an
inner Levi automorphism to restore the Cartan and the positive Levi
system. If the adjusted map on the Cartan is \(T\) and the field
automorphism is \(\sigma\), the induced map on weights is
\(\lambda\mapsto\sigma\circ\lambda\circ T^{-1}\). It permutes
the roots just described, preserving addition and hence root
strings and Cartan integers. It therefore acts by a diagram automorphism preserving
\(D\). It permutes the \(W_i\) accordingly. The inner adjustment
preserves each \(W_i\), since Levi roots have all marked
coefficients zero.

Consequently \(\bigoplus_{i\in O} W_i\) is rational in degree one
for each \(O\in\mathcal O\). It is preserved by \(\Gamma\), since
the algebraic complex Levi is connected and preserves each summand.
On this rational subspace the determinant has absolute value one
by intersection with the projected lattice. The compact part has
determinant of absolute value one as well. Taking logarithms gives
\(\sum_{i\in O}m_i\beta_i(H)=0\), as required.

For \(o=1\) the degree-one determinant alone suffices. This covers
rank one and restricted type \(A_2\), by the diagrams below. In
the other rank-two systems, \(B_2=C_2, BC_2, G_2\), the two highest
layers each consist of a single restricted root space, for two
independent roots. In simple coordinates, up to order of the nodes,
these pairs are respectively
\[
             (1,2),(1,1)\qquad (2,2),(1,2)\qquad (3,2),(3,1).
\]
The two determinants force \(H=0\). This proves the containment.

Now \(P_*/M\) is contractible of dimension \(n+r-o=d-o\).
The action of \(\Gamma\) is free and proper. Its quotient has
zero top homology for every module unless it is compact, in which
case mod-two coefficients detect the top dimension. Thus
\[
 \hd\Gamma\le d-o,\qquad
 \hd\Gamma=d-o\ \Longleftrightarrow\
              \Gamma\text{ is a uniform lattice in }P_* .
\]

\subsection{Which diagrams admit extra split directions?}

If \(o=r\), a lattice in \(N\) alone attains the bound.
Such a lattice always exists. By \cite[Proposition~6.1(3)]{Mo}
the simply connected semisimple algebraic group with the given
Lie algebra has a rational form of full real rank. The positive
weight spaces of a maximal
rational split torus give a rational form of \(\mathfrak n\).
It gives a lattice as explained below. The construction inside
\(N\) is unchanged under finite central covers.

In the split and complex cases \(o\) counts the orbits of the
ordinary irreducible diagram. In the remaining cases \(o<r\)
occurs precisely for the Lie algebras in this table.
\[
\begin{array}{c|c|c}
 & r & o\\ \hline
 \mathfrak{su}^*(2l),\ l\ge3 & l-1 & \lfloor l/2\rfloor\\
 \mathfrak e_{6(-26)} &2&1\\
 \mathfrak{so}(5,3)&3&2 .
\end{array}
\]
To check the list use the Satake diagrams in
\cite[pp.~293--294]{OS} and \cite{He}. Only \(A,D,E_6\) have
diagram symmetries. In type \(A\) reversal pairs precisely the
arrow pairs for \(\mathfrak{su}(p,q)\), whereas in
\(\mathfrak{su}^*(2l)\) the white nodes are the even positions
and have no arrows. In type \(D\) outside triality the two fork
ends are either black, of different colors, or already paired
by an arrow in the nonsplit forms. In \(D_4\), the nonsplit
orthogonal forms with at most two white nodes have no two
equivalent white nodes. For \(\mathfrak{so}(5,3)\) all nodes are
white, with two outer nodes paired. Finally in \(E_6\) the
reflection pairs only arrow pairs in EII and EIII, but joins the
two unpaired white ends in EIV.

\subsection{Lattices realizing the bound}

To realize the extra split directions we need a lattice preserved
by suitable commuting automorphisms. We begin with its construction
in the Lie algebra. Scaling a rational basis of a rational nilpotent
Lie algebra to clear the structure constants gives a full integral
lattice closed under brackets. Multiplying this lattice by a common
denominator of the finite
Baker--Campbell--Hausdorff formula makes its exponential a subgroup.
It is discrete and uniform, since the logarithms span the algebra.
Automorphisms preserving the original lattice preserve the resulting
subgroup.

We also use this construction after Galois descent. For a finite
Galois extension \(F/\Q\) and a semilinear action of its Galois
group on an \(F\)-Lie algebra, the fixed algebra is a rational
form. Indeed if \(b_j\) is a basis of \(F/\Q\), the sums of the
translates of \(b_j x\) span \(x\) over \(F\), by invertibility of
the matrix of conjugates of the \(b_j\). In an \(F\)-basis chosen
among fixed vectors, every fixed vector has rational coordinates.
A stable full integral \(\mathcal O_F\)-module closed under brackets
gives such a \(\Z\)-lattice by taking fixed points, since one can
clear denominators on a fixed basis.

It suffices to find commuting elements of \(A_*M\) normalizing the
constructed lattice \(L\) in \(N\), whose projections freely generate
a lattice in \(A_*\). Together with \(L\) they then form a torsion-free
uniform lattice in \(P_*\), by compact reduction first in \(A_*M\)
and then in \(N\). The groups have infinite covolume in \(G\) by
Borel density. We may take elements of \(A_*\) alone except for a
single cyclic generator in the last case. Hence all constructions
lift to finite covers, using the connected lift of \(NA_*\) and
any lift of that generator.

\paragraph{Split and complex groups.}
Suppose \(o<r\). In the split case an element of the connected
split torus \(A\) belongs to \(A_*\) precisely when its positive
simple-root multipliers have product one on each diagram orbit.
On each orbit we can take the multipliers to be conjugates of a
unit of norm one. To make the action preserve a lattice we use
the same permutation of nodes for Galois descent.

There is a diagram automorphism \(\tau\) whose cycles are the full
diagram orbits, given by triality in \(D_4\), reversal in \(A_r\),
and the involution in \(D_r\) for \(r\ge5\) and in \(E_6\).
Its order \(s\) is two or three and every nontrivial cycle has
length \(s\). Let \(F/\Q\) be a totally real cyclic extension of
degree \(s\), with generator \(\sigma\).

In the split rational positive root algebra with simple generators
\(x_i\), permutation of the generators by \(\tau\) defines an
automorphism by the Serre presentation \cite{Se}. Over \(F\) we
combine it with \(\sigma\) on coefficients. The \(\mathcal O_F\)-span of bracket
words in the generators is a stable full integral module, since
only bounded lengths occur. Its fixed part gives the required
lattice in the real algebra at a real embedding of \(F\).

Scale the generators by totally positive units \(a_i\) with
\(a_{\tau i}=\sigma(a_i)\), taking \(a_i=1\) at fixed nodes. The
diagonal action commutes with descent, and both it and its inverse
preserve the integral module. On each nontrivial cycle assign the
successive conjugates of a norm-one unit, independently of the
other cycles. These multipliers are realized by elements of \(A_*\)
since the simple roots are independent coordinates. The following
choices span a lattice of logarithms in each sum-zero subspace.
\begin{itemize}
\item For \(s=2\) take \(F=\Q(\sqrt2)\) and \(3+2\sqrt2\).
\item For \(s=3\) let \(z\) be a primitive seventh root of unity
and \(u=z+z^{-1}\). The field \(F=\Q(u)\) is cyclic cubic, with
\(u^3+u^2-2u-1=0\). Use \(u^2\) and \(\sigma(u^2)\). The log
vector of \(u^2\) is nonzero and has sum zero. It and its cyclic
shift are independent since the three-cycle has no real eigenline
on the sum-zero plane.
\end{itemize}
For the complex group extend the resulting integral Lie lattice
by scalars to \(\Z[\sqrt{-1}]\) before exponentiating. This doubles
its real rank in the radical and keeps the same split directions.

\paragraph{Quaternionic and octonionic entries.}
For \(\mathfrak{su}^*(2l)\) the radical consists of strictly upper
triangular quaternionic matrices. The reversal needed for quadratic
descent is negative conjugate transpose followed by reflection of
both indices about the middle. This involution preserves the lattice
of rational Hamilton quaternions with integral coordinates and
reverses the \(l-1\) successive simple restricted root spaces.
The same quadratic descent and units as above therefore apply,
with real scalars now acting on whole quaternionic entries.
Explicitly, if \(a_i\) scales
the \(i\)-th simple space, entry \((i,j)\) is multiplied by
\(a_i\cdots a_{j-1}\). These are the actions of real diagonal
matrices with successive ratios \(a_i\), rescaled to reduced norm one.

For EIV the restricted system is \(A_2\) of multiplicity eight.
In suitable coordinates the only bracket is the product
\(\mathbb O\times\mathbb O\to\mathbb O\) of octonions, between the
two simple spaces. Here is a verification. Write \(\vartheta\)
for a Cartan involution and use the norm from
\(-B(\cdot,\vartheta\cdot)\), with \(B\) the Killing form.
For the two simple restricted roots \(\alpha,\beta\) and vectors \(x,y\)
in the corresponding spaces, \([\vartheta x,y]=0\) and
\([\vartheta x,x]\in\mathfrak a\) is \(\|x\|^2\) times the
\(B\)-dual of \(\alpha\), by invariance of \(B\). Since the
adjoint of \(\operatorname{ad}x\) is \(-\operatorname{ad}(\vartheta x)\),
Jacobi gives
\[
          \|[x,y]\|^2=-\langle\alpha,\beta\rangle
                                 \|x\|^2\|y\|^2 .
\]
Rescale the output coordinate to obtain a norm composition \(b\). For fixed unit
vectors \(x_0,y_0\) identify the two inputs with the output by
\(b(\cdot,y_0)\) and \(b(x_0,\cdot)\). The resulting product has
identity \(b(x_0,y_0)\). Hurwitz's theorem \cite[Theorem~1]{Ba}
identifies it with the octonions. Use the usual integral basis
with signed basis products. The involution
\((x,y,w)\mapsto(-\bar y,-\bar x,-\bar w)\) preserves the bracket
because conjugation reverses products. Quadratic descent gives
one split direction, with reciprocal units on the two inputs.

\paragraph{The nonsplit triality case.}
For \(\mathfrak{so}(5,3)\) the real structure must interchange two
outer generators. This is the action of complex conjugation on the
roots of \(t^3-2\). We therefore let the Galois group \(S_3\) of
its splitting field permute the three outer generators of the split
\(D_4\) algebra as it permutes the roots, with the same semilinear
action on bracket words as before.
Indeed the action extends to the pinned split simple algebra,
preserving the Borel. This gives the quasi-split real form with
the indicated transposition, namely \(\mathfrak{so}(5,3)\) by
the Satake diagram. Thus the real fixed radical is exactly the
one required.

Assign the three conjugates of \(\sqrt[3]{2}-1\) to the outer
generators and one to the central generator. Substitution of
\(t=1\) in \(t^3-2\) shows that the three conjugates have product
one. These units are Galois equivariant. The scaling is realized
in the real Levi torus by taking a real logarithm of the positive
real multiplier and conjugate logarithms of the two complex
multipliers in simple root coordinates. Its split logarithm
consists of the real parts. These sum to zero on the outer orbit
and are not all zero. This gives the required cyclic projection
onto a lattice in the one-dimensional \(A_*\).

\subsection{When the group does not normalize the maximal unipotent subgroup}

The constructions give the lower bound in Theorem~\ref{thm:G}.
For the upper bound it remains to allow groups that need not
normalize the given maximal unipotent subgroup. In rank one
noncompactness suffices. In higher rank the largest normalized
radical retains enough information to give a more precise bound.

Let \(V\) be the radical of Theorem~\ref{thm:F}. Then \(N\)
normalizes \(V\) by density of \(\Gamma\cap N\), so \(V\le N\)
by maximality of \(N\) applied to \(NV\). Thus \(Q=N_G(V)\)
is a standard parabolic relative to \(P\). Indeed the only minimal
parabolic containing \(N\) is \(P\), and a maximal unipotent in
\(Q\) is contained in a minimal parabolic of \(G\) inside \(Q\),
by conjugacy in a Levi quotient. Write \(I\subseteq D\) for the
nonempty set marking \(Q\), and let \(o_V\) count orbits on \(D\)
under diagram automorphisms preserving both \(D\) and \(I\).

\begin{proposition}[Prescribing the radical]\label{prop:prescribed}
Under the hypotheses of Theorem~\ref{thm:G} with \(r\ge2\),
\(\hd\Gamma\le d-o_V\). If \(G\) admits a faithful finite-dimensional
representation, this bound is attained for every prescribed radical
\(V\) of a proper standard parabolic.
\end{proposition}

Since \(o_V\ge o\), this implies the remaining upper bound in
Theorem~\ref{thm:G}. Equality at \(d-o\) requires \(I\) to be a
union of whole orbits for the original marking. For linear \(G\)
this condition on the prescribed radical is also sufficient for
existence, since in that case the extra marking does not change
the automorphism group. In particular if \(r\ge2\) and \(o=1\), every
group attaining \(d-o\) normalizes \(N\), even without linearity.

\begin{proof}
The case \(V=N\) was proved above. Suppose \(V\ne N\) and work
first in the adjoint group. In the Levi quotient \(L=Q/V\), the
group \(N/V\) is a maximal unipotent subgroup of \(L\).

There is a difficulty with applying the determinant argument
directly. The group acts on the radical it normalizes, but it
need not act on the given maximal unipotent algebra. We shall
reconstruct a rational form of the latter from the Levi projection
and interpret the determinants as rational characters of a smaller
group.

It matters here that we recover the diagram. For instance in
split \(A_8\) take \(I=\{3\}\). The reversal no longer preserves
the marking, so \(o_V=8\). Merely summing roots of each height
separately inside and outside \(\mathfrak v\) misses the direction
with simple root coordinates
\[
                     (1,-1,0,1,-1,0,1,-1).
\]
Indeed roots are intervals. This vector changes sign under reversal
of the full interval, and also under reversal within each component
left by deleting node three. Thus at each length both the sum over
all intervals and the sum over intervals avoiding node three vanish
on the vector.

To retain the information lost in these sums, we keep the graded
Lie algebra together with the action on it. Let
\(W=\operatorname{gr}\mathfrak v\) for the lower central series,
with the rational structure from \(\Gamma\cap V\).
The representation \(\rho:L\to\operatorname{GL}(W)\) has finite
kernel. Indeed in a Levi splitting it is the action on the radical
itself, by the parabolic grading and generation in degree one.
This action is faithful on Lie algebras as in \secref{extension}.
The image \(\Delta=\rho(\overline\Gamma)\) preserves the direct sum
of the lattices on the successive quotients, so its connected
algebraic envelope \(J=(\overline\Delta^{\,\mathrm{Zar}})^\circ\)
is defined over \(\Q\). Put \(U=\rho(N/V)\). The image of
\(\Gamma\cap N\) is a uniform lattice in \(U\) by compactness
and discreteness. Thus \(U\le J\), and it too is defined over
\(\Q\), with precisely the rational structure of this lattice
by taking logarithms.

Maximality of the normalized radical forces \(J\) to be reductive.
Indeed, otherwise Borel--Tits in \(\rho(L)\) applied to \(R=R_u(J)\)
gives a proper real parabolic which
contains \(J\), hence \(U\), and its radical contains \(R\).
That radical is contained in \(U\), since \(U\) is maximal
unipotent. It is therefore normal in \(J\) and equals \(R\).
Now \(R\) is rational and normalized by \(\Delta\). Its connected
unipotent lift through \(\rho\) is a parabolic radical in \(L\)
normalized by \(\overline\Gamma\). The inverse image in \(Q\) is
a full parabolic radical contained in \(N\) and strictly larger
than \(V\). It is latticed, since the
lattice from \(\Gamma\cap N\) meets \(R\) in a uniform lattice
by rationality, and \(\Gamma\cap V\) is uniform in the kernel.
This contradicts maximality of \(V\).

Write \(b=\operatorname{rank}_{\R}J\), \(q=\operatorname{rank}_{\Q}J\).
Since \(U\) is maximal unipotent also in \(J\), we have
\(s(J)=\dim U+b\). For every finitely generated torsion-free
\(E\le\overline\Gamma\),
\begin{equation}\label{eq:arith-proj}
                \hd E\le s(J)-q .
\end{equation}
To obtain this bound from Borel--Serre we first separate the center.
After passage to finite index, \(E\) embeds by \(\rho\) into the
integral points of \(J\). The connected center of \(J\) has no
rational split direction. Indeed any rational character of \(J\)
is trivial. On
\(\Delta\cap J\) its values and their inverses have bounded
denominators, since they are given by polynomials over \(\Q\) in
the entries and the inverse determinant. Applying these bounds to
all powers shows that the values lie in \(\{\pm1\}\). Density and
connectedness then give triviality. Characters of the central
torus extend after taking powers across the finite intersection
with the derived group. The assertion on the center now follows
from the character lattice of a torus.

The projection to \(J_{\rm ad}\) preserves a lattice in the derived
Lie algebra, namely its intersection with the integral endomorphisms
of \(W\). The image therefore lies in an arithmetic subgroup of
this semisimple group of rational rank \(q\). After passage to
a torsion-free congruence subgroup of finite index there, the
Borel--Serre bound \cite{BS} gives homological dimension at most
\(s(J_{\rm ad})-q\) for the projected subgroup by restriction.
The kernel in \(E\) is discrete in the center, of homological
dimension at most \(s(J)-s(J_{\rm ad})\). The extension spectral
sequence and finite-index invariance give~\eqref{eq:arith-proj}.

By~\eqref{eq:arith-proj} and the Levi formula, it suffices to prove
\(q\ge o_V-(r-b)\). We obtain this lower bound by estimating the
rank of a family of rational determinant characters on the connected
normalizer of \(U\) in \(J\). To recover the original determinant
equations, observe that the rational Lie algebra
\[
                  \operatorname{Lie}(U)\ltimes W
\]
becomes \(\mathfrak n\) after extension to \(\R\). Indeed
a Levi of \(Q\) splits \(N\) as the product of \(V\) with the
lift of \(N/V\), and its action on \(\mathfrak v\) identifies with
the graded action. The rational group \(B=N_J(U)^\circ\) acts
by conjugation on the first summand and by its defining action on
the second. Over the reals this is the usual action on
\(\mathfrak n\) through the Levi of \(Q\), since normalizing
\(U\) is equivalent to normalizing its connected unipotent lift.

The extra marking is visible over \(\Q\). For \(r\ge3\) apply
the diagram argument of the first subsection to this rational
model. The image of the rational ideal \(W\) in the abelianization
is precisely \(\bigoplus_{i\in I} W_i\) after complexification.
Indeed a root in degree one belongs to \(\mathfrak v\) exactly
when its single white node belongs to \(I\). The inner Levi
adjustment preserves each \(W_i\), so every induced diagram
permutation preserves \(I\). Thus the sums for the refined orbits
are rational. They are invariant under \(\operatorname{Lie}(B)\)
by the real identification above, hence under \(B\) by algebraic
connectedness. Their determinants are rational characters of \(B\).
For \(r=2\) we can simply use the image of \(W\) in the abelianization
and the quotient by that image. Each accounts for one of the two
restricted simple roots, since \(V\ne N\) and the Satake pairs
have the same membership in \(I\). In this case \(o_V=2\).

The differentials of these characters on a maximal real split
torus of \(B\) are the restrictions of the \(o_V\) independent
forms defining \(\mathfrak a_*\) with the refined orbits.
Indeed \(B\) contains a maximal real split torus of \(J\), by
minimal parabolic theory. Its Lie algebra lifts to a split
subalgebra of the normalizer of \(N\), so its projection onto
\(\mathfrak a\) is injective. The kernel of that projection has
only compact and unipotent directions. In a root-height filtration
its adjoint operators are block triangular with purely imaginary
spectrum on the diagonal, so a real split semisimple element there
is zero. Thus on this \(b\)-space
the restricted characters have rank at least \(o_V-(r-b)\).

On the other hand any family of independent rational characters
of \(B\) has size at most \(q\). Restrict them to a maximal torus
defined over \(\Q\) in \(B\) \cite{Bo}. Restriction is injective on characters,
and the dimension of the invariant rational character space of a
torus equals its rational split rank, by averaging the dual pairing
over a finite splitting group. This rank is at most that of \(J\).
Consequently \(q\ge o_V-r+b\). By Theorem~\ref{thm:F}
and~\eqref{eq:arith-proj},
\[
     \hd\Gamma\le \dim V+\dim U+b-q=n+b-q\le d-o_V .
\]

\paragraph{Realizing a prescribed radical.}
Suppose now that \(G\) is linear. Starting with a group in \(P\),
we adjoin opposite unipotents in the Levi of \(Q\) to prevent a
larger radical from being normalized. To preserve discreteness we
arrange that the new elements and the original group stabilize the
same lattice in \(\mathfrak g\).

We first construct a rational form of \(\mathfrak g\) in which
\(\mathfrak n,\mathfrak v\) and the opposite maximal unipotent
algebra \(\mathfrak u^-\) of the standard Levi of \(Q\) are
rational. We also need commuting adjoint torus elements preserving
a full integral lattice in this form, with split logarithms
generating a lattice of rank \(r-o_V\) in \(\mathfrak a\).
When \(o_V=r\), the full-rank rational form of \cite{Mo} suffices.
By real inner conjugation we may arrange that the real identity
component of a maximal rational split torus is \(A\), with positive
chamber the one defining \(N\). All three algebras are sums of its
weight spaces, and no torus elements are needed.

If \(o_V<r\), we carry out the earlier constructions with the
refined orbits on the full algebra. We check in each case that
the three required subalgebras descend.
\begin{itemize}
\item In the split case use the diagram group preserving \(I\).
It is either of order two or, in \(D_4\), may be \(S_3\).
In the latter case a three-cycle still gives the same orbits.
The pinned action extends to all simple positive and negative
generators and their coroots by the Serre presentation. The
permutations preserve the three indicated algebras. Scale the
negative generators by the inverse units and fix the coroots.
The scalings commute with descent. Take an \(\mathcal O_F\)-lattice
spanned by a split Cartan basis and one vector on each root line.
It is stable under the scalings and their inverses, which act by
units. Sum its finitely many Galois translates to make it stable
under descent as well, then take fixed points. For a complex group extend the descended
rational algebra and lattice by \(\Q(\sqrt{-1})\) and
\(\Z[\sqrt{-1}]\), respectively, and restrict scalars.
\item In the quaternionic case the reversal must still preserve
\(I\). Negative conjugate transpose with index reversal acts
on the entire reduced-trace-zero algebra. The same ratios
scale every off-diagonal entry, using reciprocal products below
the diagonal, and fix the diagonal. Thus the integral coordinate
lattice over the quadratic ring is stable, and all three algebras
descend. EIV cannot occur here since a proper nonempty second
marking separates its two white nodes.
\item In the nonsplit triality case the two outer nodes joined
by the Satake arrow have the same second marking. If the third
outer node differed, \(o_V\) would equal \(r\). Thus the full
\(S_3\) descent and the units above still work, using the full
root space lattice as in the split case.
\end{itemize}

In the adjoint group take the stabilizer of this integral lattice
inside \(Q\). It is discrete and contains uniform lattices in
\(N\) and \(U^-=\exp\mathfrak u^-\). Indeed, in either rational
nilpotent algebra clear denominators both in the group law and
in the finite exponential of the adjoint action, including its
inverse. The same applies to \(V\). Thus the intersections of
the stabilizer with \(N,U^-,V\) are themselves uniform lattices.
The subgroup generated by these intersections and the torus
elements just constructed has infinite covolume by Borel density.
Its inverse image in \(G\) is finitely generated since the kernel
is finite. Here we use linearity to pass to a torsion-free subgroup
of finite index by Selberg's lemma.
The resulting group \(\Gamma\) still meets the three connected
unipotent groups in uniform lattices, by the finite covering
argument in Theorem~\ref{thm:B}.

Downstairs the torus elements normalize the intersection with
\(N\). Together they generate a torsion-free group with this
lattice as kernel and quotient \(\Z^{r-o_V}\), since the split
logarithms are independent. Its largest normalized radical is
\(N\), so Theorem~\ref{thm:F} gives homological dimension
\(n+r-o_V\). Its intersection with the adjoint image of
\(\Gamma\) has finite index in it, giving the required lower bound.

Finally \(V\) is normalized and latticed. Any larger normalized
radical would project to a nontrivial unipotent group in \(L\)
normalized by both \(N/V\) and \(U^-\), by lattice density.
These opposite maximal unipotents generate the noncompact
simple factors on Lie algebras. A unipotent Lie algebra invariant
under them would be an ideal there, hence zero, since the center
and compact factors have no unipotents. This proves maximality.
\end{proof}

\subsection{An obstruction on finite covers}

The linearity assumption in the realization part of
Proposition~\ref{prop:prescribed} cannot simply be omitted.
There is a potential difficulty in applying a central extension
obstruction to a parabolic. An element of finite order downstairs
in the Levi could lift to an element of infinite order by a
translation in the radical. We show that such translations do
not remove Deligne's obstruction in the following family.

\begin{example}\label{ex:cover}
Let \(G\) be the connected \(k\)-fold cover of
\(\mathrm{Sp}_{2m}(\R)\), with \(m\ge3\) and \(k>2\).
No group as in Theorem~\ref{thm:G} has the radical of a line
stabilizer as its largest normalized radical.
\end{example}
\begin{proof}
Suppose to the contrary that the radical \(V\) of a line stabilizer
is the largest normalized radical, and let \(h=m-1\). We first
identify the arithmetic group to which Deligne's theorem applies. In the symplectic decomposition into
a hyperbolic pair and its orthogonal complement, \(V\) is a
Heisenberg group. In exponential coordinates its law and the
Levi action are
\[
 (x,t)(y,u)=(x+y,t+u+\tfrac12\omega(x,y)),\qquad
 (a,S)(x,t)=(aSx,a^2t),
\]
where \(\omega\) is a symplectic form on \(\R^{2h}\),
\(a\in\R^\times\) and \(S\in\mathrm{Sp}(\omega)\).
These formulas follow by taking the blocks of sizes \(1,2h,1\)
in the symplectic Lie algebra. Put \(C=\Gamma\cap V\).
Preservation of the central lattice of \(C\) gives \(a^2=1\).
Passing to finite index we have \(a=1\), without changing \(V\).
Thus \(\Gamma\) lies in \(V\rtimes\widetilde S\), where
\(\widetilde S\) is the connected \(k\)-fold cover of
\(\mathrm{Sp}(\omega)\). Indeed the block inclusion induces an
isomorphism on fundamental groups, as seen on maximal compact
subgroups \(\mathrm U(h)\subset\mathrm U(m)\) by the determinant.

Write \(H\) for the projection to \(\mathrm{Sp}(\omega)\).
It preserves the lattice \(M\) projected from \(C\) to \(V/Z(V)\).
Its connected algebraic envelope is reductive by the proof of
Proposition~\ref{prop:prescribed}, since the graded action here
is the standard action plus a trivial line. It contains a maximal
unipotent subgroup by the lattice in \(N/V\), so it is the whole
symplectic group by the Killing form argument of
Lemma~\ref{lem:normal}. Now \(H\) is discrete, and
Benoist--Miquel \cite{BM} gives finite covolume since \(h\ge2\).
Normalize the central coordinate so \(C\cap Z(V)=\Z\). Then
\(\omega(M,M)\subseteq\Z\) by commutation. In a rational
symplectic basis of \(M\otimes\Q\), the stabilizer of \(M\)
is commensurable with \(\mathrm{Sp}_{2h}(\Z)\). The lattice \(H\)
has finite index in this discrete stabilizer.

We claim that, after conjugating \(\Gamma\) by a translation in \(V\)
and passing to a subgroup of finite index, every element of the
projection to \(\widetilde S\) has a lift in the resulting subgroup
whose translation lies in \(Z(V)\).

We choose the translation so that a basis of \(M\) lifts to \(C\)
with zero central coordinates, keeping the notation \(\Gamma,C\)
for the conjugates. By nondegeneracy of \(\omega\), conjugation
can add any linear functional of the horizontal coordinate to the
central coordinate. Hence \(C\) contains \((2x,0)\) for all \(x\in M\),
by the group law. After finite index the projected matrices
act trivially modulo \(2M\), so they preserve \(C\) under the
pure linear action. To see this, changing a basis vector by
\(2x\) changes the central coordinate of its lift by an integer.
For each element of \(\Gamma\) its translation part therefore
normalizes \(C\). Its horizontal coordinate belongs to
\[
             M^\sharp=\{y:\omega(y,M)\subseteq\Z\}.
\]
The affine action on the finite group \(M^\sharp/M\) allows us
to pass to the stabilizer of zero. All horizontal coordinates
now lie in \(M\).

Let \(\widetilde H\) be the new projection to \(\widetilde S\).
For each of its elements we may multiply a lift by an element of
\(C\) to make the translation central. Its remaining coordinate
modulo \(\Z\) is well defined and gives a homomorphism
\(\widetilde H\to\R/\Z\), since the Levi action on the center
is trivial. After intersection with the inverse image of
\(\mathrm{Sp}_{2h}(\Z)\), the domain has finite index in that
inverse image. It is finitely generated, so the image is a
residually finite abelian group. By Deligne \cite[p.~A203]{De},
every finite-index subgroup of the inverse image in the universal
cover contains twice the fundamental group. The preimage of every
finite-index subgroup of our restricted domain has finite index
there. Thus the class of \(2\) in \(\Z/k\Z\) lies in every such
subgroup and maps to zero by residual finiteness of the image.
Removing the resulting integral central translation with \(C\)
puts an element of order \(k/\gcd(k,2)>1\) in \(\Gamma\),
a contradiction.
\end{proof}

\section{An infinite-index subgroup of a nonuniform lattice}\label{sec:counterexample}

The subgroup \(\Pi_0\) of Example~\ref{thm:E} has homological
dimension eight, one more than the maximum in Theorem~\ref{thm:G}
for \(\mathrm{SL}_4(\R)\). That theorem requires a lattice in a
maximal unipotent subgroup. Here the intersection of \(\Pi_0\)
with the four-dimensional block radical is a uniform lattice.
After passage to finite index, the Levi projection of \(\Pi_0\)
is a product of two closed hyperbolic surface groups.

We give the construction in the setting of the arithmetic boundary
components studied by Koch and Schwermer \cite{KS}. A division
algebra over \(\Q\) split over \(\R\) makes the two hyperbolic plane
quotients compact while leaving the ambient quotient noncompact.

Let the quaternion algebra \(D=(2,3)_{\mathbb Q}\) have generators \(i,j\) with \(i^2=2,\ j^2=3,\ ij=-ji\).
Its norm is
\[
             x^2-2y^2-3z^2+6w^2.
\]
For a primitive integral zero, reduction modulo 3 forces \(3\mid x,y\), and division by 3
then forces \(3\mid z,w\), impossible. Thus \(D\) is a division algebra. Over the reals it
is split, for example by \(i=\operatorname{diag}(\sqrt2,-\sqrt2)\) and
\(j=\left(\begin{smallmatrix}0&3\\1&0\end{smallmatrix}\right)\). Let \(\mathcal O=\mathbb Z[
i,j]\), an order with the indicated four basis elements \(1,i,j,ij\).

The rational group \(\mathrm{SL}_2(D)\) of elements of reduced norm
one in \(M_2(D)\) has real points \(\mathrm{SL}_4(\mathbb R)\).
The group preserving the order lattice \(\mathcal O^2\) by left
multiplication is an arithmetic lattice by Borel and
Harish-Chandra \cite{BHC}. It is nonuniform since it contains nonidentity unipotents. The
group \(\mathcal O^1\) of norm-one units is a uniform arithmetic lattice in
\(\mathrm{SL}_1(D)(\mathbb R)=\mathrm{SL}_2(\mathbb R)\), by the arithmetic compactness
criterion since a division algebra has no nontrivial unipotents.

The diagonal split torus \(\operatorname{diag}(t,t^{-1})\) over \(\Q\) is maximal because
the derived group of its centralizer is \(\mathrm{SL}_1(D)^2\), which is anisotropic, and
the connected central torus has dimension one. The ambient arithmetic group contains
\[
    \Pi=(\mathcal O,+)\rtimes(\mathcal O^1\times\mathcal O^1),
          \qquad (a,b)X=aXb^{-1}.
\]
These are upper two-by-two block matrices with the additive group in the upper unitriangular
block and the two norm-one factors on the diagonal. Inverses preserve the order.

The exterior square covering \(\mathrm{SL}_4(\R)\to\mathrm{SO}_0(3,3)\)
sends the stabilizer of a two-plane \(W\) to the stabilizer of the
isotropic line \(\bigwedge^2 W\). To identify the norm on the upper
block with the quadratic form in \cite[\S9.1]{WP}, put \(u=(i+ij)/2\).
Then \(u^2=-1\) and \(uj=-ju\), so in the rational basis \(1,u,j,uj\) the norm is
\(q=\langle 1,1,-3,-3\rangle\). The action \(X\mapsto aXb^{-1}\)
defines a homomorphism \(\mathrm{SL}_1(D)^2\to\mathrm{SO}(q)\) with
kernel the diagonal \(\{\pm1\}\). Both algebraic groups are connected
of dimension six, so this is a central isogeny. In these coordinates
\(\mathcal O\) and \(\Z^4\) are commensurable, hence so are their
stabilizers in \(\mathrm{SO}_0(q)\). The image of \((\mathcal O^1)^2\)
and the lattice of \cite[\S9.1]{WP} have finite index in the respective
stabilizers, since both have finite covolume in \(\mathrm{SO}_0(q)\)
and the stabilizers are discrete.

To remove torsion we intersect with a torsion-free subgroup of
finite index in the ambient lattice, for instance the principal
congruence subgroup of level three in its integral representation.
This gives a torsion-free subgroup \(\Pi_0\) of finite index in
\(\Pi\). For the congruence assertion it suffices to exclude
matrices \(I+3^s A\) of prime order, \(s\ge1\), with \(A\) integral and
nonzero modulo 3. Expanding the prime power gives a first nonzero term of valuation \(s\)
for primes other than 3 and \(s+1\) for the prime 3, in either case strictly below the
valuations of all later terms.

The group \(\Pi\) is uniform in
\[
    L=M_2(\mathbb R)\rtimes(\mathrm{SL}_2(\mathbb R)\times
                              \mathrm{SL}_2(\mathbb R)).
\]
Indeed we can first reduce both diagonal coordinates into compact
sets and then reduce the additive coordinate modulo the order.
The same uniformity holds for \(\Pi_0\). The space
\(L/(\mathrm{SO}(2)\times\mathrm{SO}(2))\) is diffeomorphic to the product of \(\R^4\) with
two hyperbolic planes. The action of \(\Pi_0\) is proper with trivial stabilizers, so the
quotient is a closed aspherical manifold of dimension \(4+2+2=8\). Its top mod-two homology
is nonzero, and its contractible cover gives the matching upper bound. Thus \(\hd\Pi_0=8\).

The subgroup lies in a proper parabolic, hence cannot be a lattice in the ambient simple
group by Borel density \cite{BD}. In particular the index in the torsion-free congruence
lattice is infinite. The intersection with the full block radical contains a finite-index
subgroup of \((\mathcal O,+)\), as predicted by Theorem~\ref{thm:B}.
Thus \(\Pi_0\) attains the noncompact upper bound \(d-1\).
The two hypotheses at issue on the first page are both necessary.
The ambient lattice is nonuniform, so Corollary~\ref{thm:D} would
fail without uniformity. The subgroup \(\Pi_0\) preserves a
two-plane, showing why Theorem~\ref{thm:A} requires Zariski density.

\appendix

\section{Simultaneous lifting with arbitrary coefficients}\label{sec:lifting}

Each boundary has a lift by definition. Given finitely many
boundaries, can we lift them by a single linear map on the ambient
free module? Such lifts preserve every relation among the boundaries.
The quantifier over all coefficient modules in~\eqref{eq:hd} lets us
encode the list in a single cycle, even when the group has no
finite classifying space.

Let \(A=\mathbb Z[\Gamma]\) and fix a free resolution
\(C_*\to\mathbb Z\) of right \(A\)-modules. We use column
coordinates and take coefficients in left modules. For a
contractible free cover the cellular chains with right action
\(xg=g^{-1}x\) give such a resolution. The boundary map and its
image will be denoted by \(D=\partial_{n+1}\) and
\(B=\operatorname{im}D\), respectively.

\begin{proposition} The following conditions are equivalent.

\begin{enumerate}
\item \(\hd\Gamma\le n\).
\item \(H_{n+1}(\Gamma;M)=0\) for every \(M\).
\item For each finite list of columns \(R=(r_1,\dots,r_l)\) in \(B\), with joint basis
support \(I\subset C_n\) finite, there is a finite matrix \(X_R:A^I\to C_{n+1}\) such that
\begin{equation}\label{eq:simultaneous-lift}
D X_R R=R.
\end{equation}
The matrix can be extended by zero on all other basis vectors.
\end{enumerate}
\end{proposition}
\begin{proof}
We first identify the kernel of \(B\otimes_A M\to C_n\otimes_A M\). By right exactness applied to
\(C_{n+2}\to C_{n+1}\to B\to0\), this kernel is
\(H_{n+1}(\Gamma;M)\). Vanishing in that degree for every module
implies higher vanishing by taking free surjections onto the
coefficient modules and iterating the connecting isomorphisms.
This proves the equivalence of the first two conditions.

Any element of the kernel is a finite sum \(\sum
r_j\otimes m_j\). Given~\eqref{eq:simultaneous-lift} for its
columns, applying \(D X_R\) with codomain \(B\) to the zero image
of this sum recovers the sum itself, so it vanishes.

Conversely, for the prescribed list of columns we put the relations
from the rows into the presentation of a single \emph{left} module
\[
 M_R=\langle u_1,\ldots,u_l\mid \textstyle\sum_j R_{ij}u_j=0
                                  \ (i\in I)\rangle_A.
\]
The element \(\sum r_j\otimes u_j\) is in the kernel. If it vanishes in \(B\otimes M_R\),
right exactness for this presentation gives \(b_i\in B\) with \(r_j=\sum_i b_i R_{ij}\).
Lifts of the finitely many \(b_i\) through \(D\) give the columns
of \(X_R\). In particular any right relation \(Ra=0\) implies
\(X_R R a=0\) exactly.
\end{proof}

The same argument describes how to obtain the lifts from a
bounding chain. For \(c_j\) with \(D c_j=r_j\), the single cycle
\(z_R=\sum
c_j\otimes u_j\) represents the kernel element. If a deformation
supplies a finite bounding chain, we lift the chain to the free
generators of the presentation. Subtracting its boundary from
\((c_j)_j\) leaves a finite combination of the rows of relations
with coefficients in \(C_{n+1}\). These coefficients give \(X_R\),
as we see by applying \(D\) to the equality.

This description also works when the original resolution differs
from the cellular one. Augmentation-preserving chain maps in both
directions have composite homotopic to the identity by the free
resolution comparison theorem \cite{Br}. The bounding chain
transported back therefore bounds the image of the cycle under
this composite. Adding the homotopy correction on \(z_R\) gives a
bounding chain for the original cycle. All images of individual
chains are finite sums.

\paragraph{Reduction to fields.} It suffices to test all modules over \(\mathbb Q[\Gamma]\)
and over every \(\mathbb F_p[\Gamma]\). Indeed a resolution over \(\mathbb Z[\Gamma]\)
remains a resolution after these base changes since the integral augmented complex splits
over \(\mathbb Z\). Vanishing above \(n\) for all field modules implies it for
bounded-exponent primary modules by filtration and for torsion modules by directed unions of
finite-exponent submodules and primary decomposition. A torsion-free module embeds in its
rationalization with torsion quotient. Its exact sequence gives the same vanishing, and the
torsion submodule sequence finishes the proof. The converse follows from the base-change
observation.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}